\documentclass[11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=5.98in,textheight=8.92in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\definecolor{ink}{rgb}{0.06,0.22,0.37}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
  pdftitle={Adaptive Noisy Readings and Persistence on Irregular Records of Nonlinear Stochastic Interfaces},
  pdfauthor={Mark Gladden - Astra 6.3}]{hyperref}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}
\newcommand{\cC}{\mathcal C}
\newcommand{\evalmap}{\mathcal T}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv~#1}}
\title{Adaptive Noisy Readings and Persistence on Irregular Records of Nonlinear Stochastic Interfaces}
\author{Mark Gladden - Astra 6.3\\[3pt]\normalsize EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine up to constants the minimax squared error for estimating a bounded common level of a nonlinear planar lattice interface started flat. Each local reading adds fresh Gaussian noise of standard deviation at least one half and returns one bit. Earlier bits may direct queries to any stored time. A fixed list attains the adaptive rate. The optimal age cutoff balances a minimum energy on observations up to that age against the logarithm of the age divided by the reading budget. We prove the lower bound by localizing displacements and controlling the scores of visited regions. We also determine up to constants the negative log probability of strict positivity on prescribed compact records. In the plane the cost combines shared lifts, chaining widths and one residual penalty per small box. For the canonical stationary field in dimensions at least three it reduces to a potential problem on occupied site and time bins. The dynamics have independent Brownian forcing and even, uniformly convex nearest-neighbor energies with bounded curvature. We work on the full lattice and give interior box versions for estimation and planar persistence. We prove exact translation bounds, optimize integer allocations for a tree approximation and construct a threshold detector using exact heights.
\end{abstract}

\section{Two questions about the same interface}\label{sec:main}

How much can a reader learn about a common height by looking back through a stored trajectory? How unlikely is it that every height in a prescribed part of that trajectory is positive? The first question permits feedback. The second fixes the tested coordinates in advance. In the plane a group of nearby readings can behave like a single reading for estimating a level and still contain a large excursion. We will exhibit two clocks with identical aligned interval counts at every dyadic scale and different orders of persistence cost (Section~\ref{sec:examples}).

\subsection{Model and adaptive estimation}

Write $z=(x,t)$ for a site and time and use
\[
 \rho(z,z')=\max\{|x-x'|_\infty,\sqrt{|t-t'|}\}.
\]
All spatial distances below are in the supremum norm. On nearest-neighbor edges of $\Z^d$ choose fixed even potentials $V_e$, possibly different on every unoriented edge. The dynamics are
\begin{equation}\label{eq:sde}
 \dd X_x=b_x(X)\dd t+\sqrt2\dd B_x,\qquad
 b_x(X)=\sum_{y\sim x}V'_{xy}(X_y-X_x)
\end{equation}
with independent standard Brownian motions. For estimation assume $V_e\in C^2$ and $0<\lambda\le V_e''\le\Lambda$. All dynamics and noise levels are known. Constants in $\lesssim$ and $\asymp$ depend only on $d,\lambda,\Lambda$ unless indicated. Logs are natural unless marked otherwise, and $\log^+ x=\max(0,\log x)$.

In the plane start flat at an unknown level $\theta\in[-1,1]$ at time zero. Work on the full lattice or in a finite lattice box with exterior neighbors fixed at $\theta$. The centered field $Z=X-\theta$ has the zero-level law for every $\theta$ and mean zero by symmetry. Take a nonempty finite menu $E$ of heights at ages $16\le t\le T$, with each test at distance at least $16\sqrt T$ from the exterior in a box. The same results hold for nonempty compact menus with measurable procedures.

A reader has $n\ge1$ conversions. At each step the reader picks $z\in E$ and a measurable binary rule using the earlier bits and independent randomness. The rule gets only $X_z+sG$ at this step, where $G$ is a fresh standard normal independent of the field and all previous noise, and $s\ge1/2$. Repetitions, parallel readings, early stopping and access to earlier stored times are allowed. The transcript consists of the seed, the choices, the stopping decision and the returned bits. The decoder sees this transcript. The reader has no access to unreported analog values when making later choices. We minimize the worst expected squared error for $\theta$ over all such procedures and decoders, writing $\cR(E,n,s)$ for this risk.

For each dyadic $L=2^k$, $k\ge0$, form \emph{access cells} by intersecting the age range $[16L^2,64L^2)$ with the spatial grid of side $L$. Unless specified otherwise all grids start at zero and are half-open. Scale sums below run over powers of two. Put
\begin{align}
 K^a_{ij}
 &=\begin{cases}
  1+\log^+\!\bigl(L/(1+\rho(i,j))\bigr)& i,j\text{ in the same cell},\\
  0 &\text{otherwise},
 \end{cases} \label{eq:acell}\\
 I(S)&=\inf\{w^\top K^a w:\ w\ge0,\ \textstyle\sum_i w_i=1,\
                      \supp w\subseteq S\},\qquad I(\varnothing)=\infty .\nonumber
\end{align}
Here and below probability weights have finite support. Heights in different cells can be correlated. The zeros separate only the energy calculation. In fact, writing $I_B=I(S\cap B)$ for the occupied cells of $S$, we have
\[
 I(S)^{-1}=\sum_B I_B^{-1}.
\]
For fixed cell masses $\omega_B$ the infimum is $\sum_B \omega_B^2 I_B$. Minimizing under $\sum_B\omega_B=1$ gives masses proportional to $I_B^{-1}$.

\begin{thm}[Adaptive noisy readings]\label{thm:main}
Write $E_{\le u}=\{z\in E:t_z\le u\}$. In the planar experiment,
\begin{align}
 D_n&=\inf_{16\le u\le T}\left\{I(E_{\le u})+\frac{\log u}{n}\right\}
 \asymp \inf_{\substack{S\subseteq E\\1\le |S|\le n}}I(S),\label{eq:cutoff}\\
 \cR(E,n,s)&\asymp 1\wedge\left(D_n+\frac{s^2}{n}\right).\label{eq:risk}
\end{align}
A list fixed before the first reading attains this order. If all ages also lie in $[\sqrt T,T]$,
\begin{equation}\label{eq:late}
 \cR(E,n,s)\asymp 1\wedge\left(I(E)+\frac{s^2+\log T}{n}\right).
\end{equation}
\end{thm}

The cap matters even at late ages. With a single conversion the term $\log T/n$ can grow without bound, whereas the constant estimate zero has risk at most one. The quantity $D_n$ itself has no cap.

For example, take $V_e(v)=(v^2+1-\cos v)/2$ on every edge, so $1/2\le V_e''\le3/2$. Put $j=1+\log L$ and offer the sites $(iL,0)$, $1\le i\le\lceil j^4\rceil$, at age $T=16L^2$ in a sufficiently large box. Each site occupies a separate cell. Thus $K^a$ is $j$ times the identity and $I(E)\asymp j^{-3}$. With $s=1$ and $n=\lceil j^2\rceil$, electronics cost order $j^{-2}$. The risk is of order $j^{-1}$ even under feedback, by \eqref{eq:late}.

\subsection{Persistence on a prescribed record}

Set $\theta=0$. For persistence and its detection it suffices that each even $V_e$ be differentiable and
\begin{equation}\label{eq:secant}
  \lambda\le\frac{V'_e(v)-V'_e(u)}{v-u}\le\Lambda\qquad (u\ne v).
\end{equation}
Let $E$ be a nonempty deterministic finite or compact record. Write
\[
 A_E=\{Z_z>0\ \text{for all }z\in E\},\qquad D(E)=-\log\Prob(A_E).
\]
In the plane take ages $[1,T]$, with flat zero start, on the lattice or in a zero-clamped box with the same $16\sqrt T$ margin. The following forest uses different grids from \eqref{eq:acell}.

In each band $[L^2,4L^2)$, $L=2^k$ with $k\ge0$, set $J=1+\log L$ and $R=2^{\lfloor k/2\rfloor}$. Keep occupied grid boxes of spatial side $r$ and duration $r^2$ for $r=L,L/2,\ldots,R$, with inclusion as ancestry within the band. There are three root time bins per band. A compact record meets only finitely many boxes, since its spatial projection is finite and its ages are bounded. For each leaf $g$, write $E_g=E\cap g$, $J_g=J$, and choose a maximal subset $S_g\subseteq E_g$ with pairwise $\rho$-distances at least one. Such sets are finite. Use the metric $d_*(z,z')=\sqrt{\log(1+\rho(z,z'))}$ and the width
\begin{equation}\label{eq:gamma}
 \gamma_2(S,d_*)=\inf_{(\mathcal P_l)}
 \max_{z\in S}\sum_{l\ge0}2^{l/2}\diam_{d_*}(\mathcal P_l(z)).
\end{equation}
The partitions refine, start with one part, and have at most $2^{2^l}$ parts at level $l$. The notation $\mathcal P_l(z)$ means the part containing $z$. They may end in singletons. Concavity of the transform of $\rho$ gives the triangle inequality.

\begin{thm}[Planar persistence]\label{thm:plane}
Assign a nonnegative increment $u_v$ to each occupied node. Include the leaf itself among its ancestors $v\succeq g$. Put
\[
 h_g=\sum_{v\succeq g}u_v,\qquad b_g=\sqrt{J_g}+\gamma_2(S_g,d_*).
\]
Then
\begin{equation}\label{eq:plane}
 D(E)\asymp
 \min_{\substack{u\ge0\\h\ge b}}
 \left\{\sum_v u_v^2+\sum_g e^{-h_g^2/J_g}\right\}.
\end{equation}
In particular $D(\{x\}\times[1,T])\asymp (1+\log T)^3$.
\end{thm}

The constraints put each exponential on its convex range, since the second derivative of $e^{-h^2/J}$ is $(4h^2/J^2-2/J)e^{-h^2/J}$ and $h\ge\sqrt J$. The first term allows several leaves to share part of a lift. A whole leaf pays one residual penalty. Its internal geometry enters separately through $b_g$.

\begin{thm}[Stationary persistence]\label{thm:stat}
For $d\ge3$ take the full-lattice limit of flat zero starts in the remote past, driven by the same two-sided noises. For each nonempty piece $E_g=E\cap(\{x\}\times[k,k+1))$, $k\in\Z$, keep one arbitrary representative $z_g\in E_g$. With $K_{gg'}=(1+\rho(z_g,z_{g'}))^{2-d}$,
\begin{equation}\label{eq:stat}
 D(E)\asymp\inf_{a\ge0}
 \left\{a^\top K a+\sum_g\exp\bigl(-(Ka)_g^2\bigr)\right\}.
\end{equation}
\end{thm}

This choice of stationary law excludes an additional random constant height. No uniform assertion up to a clamped boundary is made in Theorem~\ref{thm:stat}.

\begin{cor}[Ideal detector]\label{thm:detect}
In either persistence setting a fixed nonnegative linear combination of finitely many exact heights on $E$ admits a threshold bit $B$ with
\[
 \KL\bigl(\cL(B\mid A_E)\Vert \cL(B)\bigr)\asymp D(E).
\]
The statistic can use one representative per piece, with a finer planar partition specified in Section~\ref{sec:detector}.
\end{cor}
This bit is formed \emph{after} combining exact heights. Its input requirements can grow with the record. The result gives no conversion budget for noisy local access.

\subsection{Exact translations and equilibrium estimation}

Return to the $C^2$ assumption and the level experiment. For $d\ge3$ use the canonical stationary field of Theorem~\ref{thm:stat} translated by $\theta$, or a finite box with exterior level $\theta$ at Gibbs equilibrium with density proportional to $\exp(-\sum_e V_e(\nabla_e X))$ on the interior variables, where the sum includes all edges meeting the interior. Take a nonempty compact menu, set $D_0=1+\diam_\rho E$ and in a box require distance at least $16D_0$ from the exterior. Times are arbitrary. In this regime use
\begin{equation}\label{eq:power}
 K^a_{ij}=(1+\rho(i,j))^{2-d}
\end{equation}
in the definition of $I$. Write $P_\theta^E$ for the law of the exact joint record in either experiment.

\begin{thm}[Record translation and equilibrium estimation]\label{thm:kl}
For either estimation experiment, in a box or on the full lattice, and $\theta,\theta+h\in[-1,1]$,
\[
 \KL(P_{\theta+h}^E\Vert P_\theta^E)\asymp h^2/I(E).
\]
For the equilibrium experiment in $d\ge3$,
\[
 \cR(E,n,s)\asymp 1\wedge\bigl(I(E)+s^2/n\bigr).
\]
The equilibrium lower risk bound allows noisy analog feedback.
\end{thm}

The distinction between the two estimation experiments is visible on the diagonal. In equilibrium $K^a_{ii}=1$, whereas in the plane $K^a_{ii}\asymp\log t_i$. Thus a list of $n$ late planar readings incurs a cost even when the full record has very small energy. Theorem~\ref{thm:main} shows that bit feedback cannot remove this cost. Section~\ref{sec:score} explains why the fixed-list converse alone does not imply the adaptive one.

\subsection{Orientation and related results}

Sections~\ref{sec:heat}--\ref{sec:schedule} prove the translation bounds for finite box records and construct the reading lists. Sections~\ref{sec:score}--\ref{sec:complete} prove the adaptive lower bound and extend the statistical results to compact menus and the full lattice. The persistence proofs in Sections~\ref{sec:geom}--\ref{sec:tails} can be read directly after Section~\ref{sec:heat}. Section~\ref{sec:detector} constructs the detector, and Section~\ref{sec:examples} works out several geometries and tests the boundary assumptions.

The same heat equation enters the two proofs in different ways. For an arbitrary statistical test we must translate every coordinate by exactly the same amount. An upper obstacle enforces that equality. A second construction localizes infinitesimal translations so that only visited regions contribute to the score. For persistence an upward overshoot is harmless. The difficulty is to prove that success pays for both internal excursions and residual failures, even when many tests are simultaneous.

For Gaussian observations of covariance $C>0$, the information about a common mean is $\mathbf1^\top C^{-1}\mathbf1$. Pronzato and Zhigljavsky \cite[\S2 and Theorems 3.1--3.4]{PZ} discuss signed and probability designs. For nonlinear interfaces see Andres and Taylor \cite[(5.9) and Corollary 5.9]{AT} on equilibrium covariance. For a related continuum result on exact cutoffs see Nguyen and V\'eron \cite[Proposition 2.6]{NV}. For rough lattice conductances unequal opposite edges can turn a ramp of slope $1/r$ into drift of order $1/r$ even where its second differences vanish. Our controls respond to the evolving conductances. For shift coupling and differentiation compare Wang \cite[Theorems 2.1--2.2]{Wang}.

Dembo and Mukherjee \cite[Theorem 1.2, (1.15)--(1.17), Corollary 1.10 and Remark 1.11]{DM} treat Gaussian persistence and report the earlier squared-log to cubed-log bounds on the planar flat harmonic trace. Their separated-block comparison appears in (2.9)--(2.16). For stationary Gaussian fields on growing balls and a capacity shift estimate see Feldheim, Feldheim and Muirhead \cite[Theorems 1 and 5, Lemma 3.1]{FFM}. Static entropic repulsion for convex interfaces is discussed in Funaki \cite[Theorems 7.1--7.2]{Funaki}. Li and Shi \cite[Theorems 0.1, 0.3 and 0.4]{LS} combine Dirichlet and exponential costs for a moving wall in the static Gaussian setting. Here the time sets can change from site to site, and the comparison constants are uniform over their geometry.

\section{Noise response and positive energies}\label{sec:heat}

\subsection{Pathwise comparison}

On the lattice solve \eqref{eq:sde} from finite time in the Hilbert space with squared norm $\sum_x e^{-|x|_\infty}|Z_x|^2$. Neighbor shifts are bounded, the drift is globally Lipschitz by \eqref{eq:secant}, and Brownian noise has finite weighted trace. The integral equation has a unique continuous solution by Picard iteration, with finite expected squared supremum norm on bounded intervals by Gronwall and the Brownian maximal inequality. Projection onto increasing boxes with zero extension gives convergence in this norm in mean square. Indeed write the projected drift as $\Pi b(\Pi Z)$, compare the integral equations and apply Gronwall to the vanishing tails of the noise, drift and initial profile. The centered law is symmetric under sign reversal.

Use counting measure times Lebesgue measure, with norm $\|\cdot\|_2$ and spatial norm $\|\cdot\|_{2,x}$. Adding $\int f\dd t$ to the Brownian paths, $f\in L^2$, changes the field by a solution of
\[
 (\partial_t-L_t)v=\sqrt2 f,\qquad
 L_tu(x)=\sum_{y\sim x}a_{xy}(t)(u_y-u_x),\qquad
 \lambda\le a_{xy}=a_{yx}\le\Lambda.
\]
The rates are the secants between the two realized gradients, taking $\lambda$ at equality. Symmetry follows from oddness of $V'_e$. The equation is pathwise. Freeze these rates and write $P_{t,s}(x,y)$ for its evolution kernel from $s$ to $t$, equivalently the transition row starting at $(x,t)$ and running backward to $s$. Variation of constants gives the response by integration against $\sqrt2 P_{t,s}$. Bounded rates justify this representation also in the weighted space by iteration, with Poisson tails for jump counts. Throughout, the kernels are used as deterministic bounds on differences. We never assume independence after fixing the rates.

For measurable symmetric elliptic rates on the full lattice we use the following consequences of the heat bounds of Delmotte and Deuschel \cite[\S1 and Propositions 4.2--4.3]{DD}. Appendix~\ref{sec:heatproof} gives a direct proof. For $a=1+\sqrt{t-s}$,
\begin{align}
 \sqrt2 P_{t,s}(x,y)&\le C a^{-d}e^{-c|x-y|_\infty/a},\label{eq:heat}\\
 P_{t,s}(x,y)&\ge c_A a^{-d}
 \quad(t-s\ge1,\ |x-y|_\infty\le A\sqrt{t-s}).\label{eq:nearheat}
\end{align}
In the cited estimates one can take exponential parameter $1/a$ for the upper bound, and the lower exponent is bounded on each fixed diffusive ball. Reversing the deterministic clock is allowed. Extend and kill to obtain the upper bound in a box. For $z=(x,t)$ write $H_z(y,s)$ for the right side of \eqref{eq:heat} with the indicator of available past times $s<t$ included.

For every $\zeta>0$ we can choose $\eta>0$ so that a full walk exits distance $r\ge1$ within time $\eta r^2$ with probability at most $\zeta$. The terminal probability beyond $r/2$ is uniformly small by summing \eqref{eq:heat} for large $r$ and using bounded jump rates on remaining bounded radii. After an exit, return within $r/2$ of the start by the terminal time has at most the same small bound, by restarting at exit (or use $r/3$ for endpoint ties). This proves the assertion. In particular the killed row has mass at least $1/2$ in the ball of radius $r$ at such lags if the ball is interior.

\subsection{Concentration, changes of measure and association}

Write $P$ for the free driver law. If a functional $F$ changes by at most $A\|f\|_2$ under every such input, then
\begin{align}
 \log\E_P e^{t(F-\E_P F)}&\le t^2 A^2/2,\nonumber\\
 |\E_\nu F-\E_P F|&\le A\sqrt{2\KL(\nu\Vert P)}.\label{eq:entropy}
\end{align}
Condition on increasing finite orthonormal sets of white-noise coordinates. Integration over the independent remainder preserves the Lipschitz bound. Apply Gaussian concentration \cite[Theorem 3.25]{VH} and use martingale convergence and Fatou. The second bound follows by testing entropy with $\pm tF$ and optimizing. These arguments apply on any fresh interval with the entire preceding path fixed. For a deterministic input $f$, the translated driver law $P_f$ has likelihood $\exp(W(f)-\|f\|_2^2/2)$, where $W(f)=\sum_x\int f_x\dd B_x$. Consequently for every event $A$,
\begin{equation}\label{eq:shift}
 P(A)\ge P_f(A)^2 e^{-\|f\|_2^2}.
\end{equation}

The field is positively associated. Interpolate finitely many driving paths linearly on a mesh and set the other drivers to zero. Every height is increasing in each independent increment by row positivity. For product laws the covariance of increasing functions is nonnegative by the one-variable inequality (use an independent copy) and induction by conditioning. Pass to bounded continuous increasing tests using convergence of the input paths and the solution map. This applies also to infima on subsets of a compact record, since uniform convergence on the finitely many occupied sites suffices. Monotone continuous approximations of half-line indicators give strict and weak threshold versions. The same arguments pass to the stationary limit below.

\subsection{Envelope products}\label{sec:products}

Set $q_i(z)=(1+\rho(i,z))^{-d}$. We have $H_i\le Cq_i$. For $d>2$ on the whole space-time axis,
\begin{equation}\label{eq:gram}
 \ip{q_i}{q_j}\asymp (1+\rho(i,j))^{2-d}.
\end{equation}
Indeed a parabolic ball of radius $r\ge1$ has volume comparable to $r^{d+2}$. For $D=1+\rho(i,j)$, in the region within $2D$ of either endpoint the farther factor is $O(D^{-d})$ and the nearer integrates to $O(D^2)$ by dyadic summation. Subsequent dyadic shells cost $O(r^{2-d})$ each. A ball of radius $D$ about one point gives the reverse bound. In two dimensions cutting the kernels at a fixed multiple of $L$ instead gives an upper bound $C[1+\log^+(L/D)]$ by counting shells.

For either choice of access kernel we claim for $p_i\ge0$ that
\begin{equation}\label{eq:positive}
 \norm{\sum_i p_i H_i}_2^2\le C p^\top K^a p.
\end{equation}
Only the plane requires more work. We give the proof for bands $[\beta L^2,4\beta L^2)$ with $\beta=16$ or $1$ and roots of spatial side $L$, allowing a bounded number of root time bins per band. At each common time the spatial product of two envelopes sums to at most
\[
 C a_*^{-2} e^{-c|x_i-x_j|_\infty/a_*},
 \qquad a_*=\max(1+\sqrt{t_i-s},1+\sqrt{t_j-s}).
\]
Keep half of each exponential for separation and sum the narrower profile. In a single band integrate from $a_*=1+\sqrt{|t_i-t_j|}$ to $CL$ with $\dd s$ in absolute value at most $2a_*\dd a_*$. Splitting at spatial separation gives $C[1+\log^+(L/D)]$, and for separation greater than $CL$ gives $C e^{-c|x_i-x_j|_\infty/L}$. Thus nearby roots can be paired by Cauchy--Schwarz on their full sums, with bounded degree, and distant roots by summable exponential rows on root masses. Each squared root mass is paid by the within-root energy. Adjacent bands are paired by Cauchy--Schwarz on complete band sums.

For $M\ge4L$ the later width is comparable to $M$ throughout the common past. Integrated products between roots $B,B'$ are bounded by
\[
 C(L/M)^2\exp\{-c\,\dist_{\rm space}(B,B')/M\}.
\]
Row sums over the $M$ grid are $O((L/M)^2)$ and column sums over the $L$ grid are $O(1)$ by counting spatial boxes. Cauchy--Schwarz with these entries as weights gives operator norm $O(L/M)$. Summing over band gaps uses $\sum_{j\ge2}2^{-j}<\infty$ and $2ab\le a^2+b^2$. This proves \eqref{eq:positive}. The proof also applies to any uniform within-band bound that pays the squared root masses.

In particular a positive weighted sum of heights has squared input Lipschitz constant at most $C p^\top K^a p$. The same holds for a sum of functions of individual heights with Lipschitz constants at most one. This comparison on positive weights does not imply an order on inverses of covariance matrices.

\subsection{The canonical stationary limit}\label{sec:limit}

In a box the synchronous difference of two solutions has zero boundary and obeys a symmetric elliptic equation. Its squared spatial norm decreases exponentially by the Dirichlet gap, since its derivative is at most $-2\lambda$ times the sum of the squared spatial differences, including the edges to the clamp. Integration by parts in the Gibbs density gives invariance since $b$ is minus the energy gradient and the noise coefficient is $\sqrt2$. Uniform convexity and the clamp ensure integrability and finite moments. Thus remote flat starts converge to equilibrium and the moment bounds from \eqref{eq:entropy} and \eqref{eq:positive} persist.

Here is a uniform comparison for $d>2$ that also constructs the full-lattice limit. Couple two zero starts by the same noise, each at least $2H$ before an endpoint $(x,t)$, $H\ge 2$. Write $U$ for their difference. For every $s\in[H,2H]$,
\[
 U_x(t)=\sum_y p_s(y)U_y(t-s),\qquad
 \int_H^{2H}\|\nabla p_s\|_{2,x}^2\dd s\lesssim H^{-d/2}.
\]
Here $p_s$ is the backward row for the difference, and the gradient norm sums unoriented edge squares. The integral follows by differentiating $\|p_s\|_{2,x}^2$, using symmetry and $\|p_H\|_{2,x}^2\lesssim H^{-d/2}$ by \eqref{eq:heat}. For killed rows extend both row and difference by zero and include boundary edges.

Average the identity over $s$ and replace $p_s$ by its averages on disjoint spatial cubes of integer side $r=\lfloor H^{1/4}\rfloor$. For either start, the average field on any such cube has mean absolute value $O(r^{(2-d)/2})$ by \eqref{eq:positive} and shell counting with uniform mass $r^{-d}$ (allow zero extension). The deterministic upper bounds from \eqref{eq:heat} on the row masses of the cubes sum to $O(1)$. Hence the replaced expression is $O(r^{(2-d)/2})$ in mean absolute value, without conditioning on the row.

For cubes meeting the ball of radius $B\sqrt H$ about $x$, $B\ge2$, the replacement error in mean absolute value is at most
\[
 C r\,(H^{-1-d/2})^{1/2}(B^d H^{d/2})^{1/2}.
\]
Indeed the cube Poincar\'e inequality bounds the squared row deviation by $Cr^2$ times the gradient energy there (telescope along coordinates and use Cauchy--Schwarz). Apply Cauchy--Schwarz in space, averaged lag and probability, using the uniform second moments of $U$. The outside error is $O(e^{-cB})$ by the deterministic envelope for both row and cube averages. Sending $H$ and then $B$ to infinity proves the Cauchy property uniformly in the endpoint and box.

Uniform fourth moments upgrade this convergence to mean square. Summing with the spatial weights and applying Lipschitz stability from the left endpoint of a fixed time window gives convergence on continuous path windows. The limit is a time-translation equivariant function of the two-sided noises, hence stationary. It agrees locally with the limit of expanding box equilibria by first approximating uniformly by remote flat starts, then taking boxes to the lattice at fixed horizon. The limit inherits the centered moment and association bounds. The limit at the beginning of each window is measurable with respect to the preceding noise. It evolves by the same integral equation on that window, by Lipschitz stability. This permits conditioning on the past before using a fresh noise direction. In the stationary arguments below the constants for remote flat starts are uniform in the starting time.

\section{Translating every reading exactly}\label{sec:contact}

Work first in a box on a finite menu. Write $A=1/I(E)$, let $w$ minimize the probability energy, and set $\mu=w/I(E)$. Variation toward each point mass gives
\begin{equation}\label{eq:potential}
 (K^a\mu)_i\ge1\quad(i\in E),\qquad
 \mu^\top K^a\mu=A.
\end{equation}
This includes coordinates of zero minimizing mass.

\begin{lem}[Capped control]\label{lem:control}
Starting from zero displacement with zero exterior values, one can arrange
\[
 (\partial_t-L_t)u=g,\qquad 0\le u\le1,\qquad
 u|_E=1,\qquad 0\le g,\quad\|g\|_2^2\le C A .
\]
Preparation begins at time zero in the plane and at $\min_i t_i-16D_0^2$ in higher dimensions. The rule is causal for given rates. It also works when $L_tu$ is the drift difference $[b(X+hu)-b(X)]/h$ for a given adapted path $X$ and $h\ne0$.
\end{lem}

\begin{proof}
Let $Q_r(x,t)$ be the closed spatial ball of radius $r$ times $[t-r^2,t]$. In higher dimensions prescribe $F=B\sum_i\mu_i q_i$ restricted to the working cylinder of sites and times. In the plane use
\[
 F=B\sum_{\text{cells }C_0}
 \ind_{\bigcup_{i\in E\cap C_0}Q_{2L}(i)}
             \sum_{j\in E\cap C_0}\mu_j q_j .
\]
The cut applies to the entire cell sum, including on cylinders about targets of zero mass. These unions have bounded overlap since their times are in $[12L^2,64L^2]$ and their spatial extent is $O(L)$. The shell estimates of Section~\ref{sec:products} give $\|F\|_2^2\le C B^2 A$.

Solve with proposed source $F$, reflecting down at one coordinatewise. For an unconstrained integral path $y$ subtract $\sup_{s\le t}(y(s)-1)_+$ at time $t$. This map is 2-Lipschitz in the uniform norm, so the integral equation with either Lipschitz drift is solved by iteration on short intervals. The correction is absolutely continuous and supported on contact. There $L_tu\le0$ and $\partial_tu=0$ almost everywhere, so $g=-L_tu\in[0,F]$. Away from contact $g=F$. Comparison with zero gives nonnegativity. In the difference case secants give the required symmetric rates after solving.

Put $v=1-u$. On $\{v>0\}$, $\partial_t v=L_tv-F$ with exterior value one for $v$. For every interior dyadic $r\ge1$ and $v(z)>0$,
\begin{equation}\label{eq:growth}
 \sup_{Q_r(z)}v\ge v(z)+c r^2\inf_{Q_r(z)}F .
\end{equation}
To prove this take $0\le b_0<v(z)$ and $m=\inf_{Q_r(z)}F>0$, the zero case being immediate. Suppose $M=\sup_{Q_r(z)}(v-b_0)_+\le\eta m r^2$. For $r\ge2$ start a backward walk anywhere in $Q_{r/2}(z)$ above $b_0$. Stop on reaching $v\le b_0$, moving distance $r/2$ from the starting site, or waiting $M/m$. Choose $\eta$ small so all stopped points remain in $Q_r(z)$ and the spatial exit probability is at most $1/8$. The backward drift of $v-b_0$ is $F$ before stopping. Thus the starting surplus is at most the expected stopped surplus less $m$ times the expected duration. A full timeout contributes at most zero, as does reaching the lower level. Only spatial exit can contribute positively, by at most $M$. Hence the supremum on the half cylinder is at most $M/8$, and we can repeat with the same lower bound $m$.

At radius one the center above $b_0$ has derivative at most $(2d\Lambda\eta-1)m\le-m/2$ using all neighbors in the unit cylinder. A positive terminal surplus would stay positive going back for one unit and exceed $\eta m$ there. This contradiction, followed by $b_0\uparrow v(z)$, proves \eqref{eq:growth}.

Suppose $v(i)>0$. At each radius $r=1,2,\ldots$ doubling successively, apply \eqref{eq:growth} at a maximizer in $Q_r(i)$, whose own cylinder fits in $Q_{2r}(i)$. Stop at $L$ in the plane and at the first dyadic $r\ge D_0$ otherwise. All cylinders fit the preparation and clearance since in the latter case $2r\le4D_0$. Telescoping gives
\[
 1\ge c\sum_r r^2\inf_{Q_{2r}(i)}F\ge c' B (K^a\mu)_i .
\]
For the first inequality, if $M_r=\sup_{Q_r(i)}v$, the gain $M_{2r}-M_r$ is at least the corresponding summand times $c$. These gains telescope and $0\le v\le1$. For the second, each $j$ with $\rho(i,j)\le r$ satisfies $\rho(j,z)\le3r$ throughout $Q_{2r}(i)$ and contributes at least $cB\mu_j r^{2-d}$ at that scale, using only the target cell in the plane. Above two dimensions the first containing scale suffices. In the plane count every containing scale, and at $r=L$ include even the remaining charges of the cell since its diameter is at most $7L$. This contradicts \eqref{eq:potential} for fixed large $B$.
\end{proof}

\subsection{Entropy of the record}

The input cost has the right order even for a signed source producing $u|_E\ge1$. Indeed variation of constants, \eqref{eq:positive} and Cauchy--Schwarz give
$1\le\sum_i w_i u_i\le C\sqrt{I(E)}\|g\|_2$.

For the upper entropy bound include the initial state in $P$, independent of subsequent Brownian increments. Use $Y=X+hu$ with the drift difference of Lemma~\ref{lem:control}. It has drift $b(Y)+hg$, with the same clamp and initial value as $X$. Set $H=hg/\sqrt2$ and
\[
 \frac{\mathrm{d}Q}{\mathrm{d}P}=\exp\left(-\int H\cdot\dd B-\tfrac12\|H\|_2^2\right).
\]
The deterministic energy bound implies the exponential martingale condition also given the initial state. Girsanov's theorem restores the free law of $Y$ under $Q$, with unchanged initial distribution. Under $P$ its record equals $X_E+h$ exactly, hence has law $P_{\theta+h}^E$. Data processing gives
\[
 \KL(P_{\theta+h}^E\Vert P_\theta^E)
 \le\KL(P\Vert Q)=\tfrac14 h^2\E_P\|g\|_2^2\le C h^2/I(E).
\]
For the reverse bound test relative entropy with $a\sum_i w_i(X_i-\theta)$. Its mean under the translated law is $ah$, and its log moment generating function under the original law at unit argument is at most $C a^2 I(E)$ by \eqref{eq:positive} and \eqref{eq:entropy}. Optimize over $a\in\R$. This proves the entropy comparison for finite box records.

\section{From energy to a finite reading schedule}\label{sec:schedule}

\subsection{Testing and calibration}

Two parameters a distance $h$ apart with transcript total variation at most $1/2$ force worst squared error at least $h^2/16$ by decoding the closer parameter. The whole exact record followed by the reader is a common randomization for both levels. By Pinsker's inequality and the entropy upper bound this yields a floor $c(1\wedge I(E))$. Separately reveal the centered field and random seed, even allowing noisy analog returns. At the same history the next choice is the same and the Gaussian means differ by $h$. Padding after stopping, the chain rule gives relative entropy at most $nh^2/(2s^2)$. This gives the floor $c(1\wedge s^2/n)$. Taking the maximum proves the equilibrium converse.

For \eqref{eq:cutoff}, any probability supported on at most $n$ points has a weighted median age $u$. Its mass at or below $u$ costs at least $I(E_{\le u})/4$ by entrywise nonnegativity. Its mass at or above $u$ costs at least $c\log(u)/n$ by the diagonal and Cauchy--Schwarz. Take the larger bound. Conversely draw $n$ times independently from a minimizing probability below $u$. Its empirical measure $\widehat w$ has expected energy
\begin{equation}\label{eq:sample}
 (1-1/n)I(E_{\le u})+n^{-1}\sum_i w_i K^a_{ii}
 \le I(E_{\le u})+C\log(u)/n.
\end{equation}
Fix a list attaining at most this bound. Above two dimensions use the full menu, with extra cost at most $1/n$. Approximate minimizers give the same conclusions for infima.

For the chosen list add independent comparator noise at each visit so that total noise variance is $\sigma^2=s^2+\log u$ in the plane, and use $\sigma=s$ above two dimensions. Report whether the result is nonnegative. Given the field, the bit average has variance at most $1/(4n)$ and expectation $\sum_i\widehat w_i\Phi(X_i/\sigma)$ with $\Phi$ the standard normal distribution function. By \eqref{eq:positive} the latter has variance at most $C\widehat w^\top K^a\widehat w/\sigma^2$. Each height has second moment at most $C\sigma^2$ uniformly on the level interval by the diagonal bound and $s\ge1/2$. Thus it lies in $[-C'\sigma,C'\sigma]$ with probability at least $1/2$. Differentiating the known unconditional bit mean in $\theta$ gives derivative at least $c/\sigma$, by the normal density on that interval after scaling. Clip the empirical bit average to the range of this mean and invert. Squared risk is at most
\[
 C\left[1\wedge\left(\widehat w^\top K^a\widehat w+\sigma^2/n\right)\right].
\]
This proves the upper bounds and completes the finite-box equilibrium result. In \eqref{eq:late} every nonempty truncation has $\log u\ge(\log T)/2$ and choosing $u=T$ gives the other direction.

\subsection{Exact integer allocation for a tree approximation}\label{sec:tree}

We give a deterministic alternative to searching over cutoff ages. Its optimization target is a tree energy, distinct from the covariance of the heights and from any added noise. Let $t_0$ be the minimum time and $x_0$ the vector of coordinatewise spatial minima. Use the label
\begin{equation}\label{eq:label}
 c_r(t,x)=\left(\left\lfloor\frac{t-t_0}{r^2}\right\rfloor,
                  \left(\left\lfloor\frac{x_j-x_{0,j}}r\right\rfloor\right)_{j=1}^d\right).
\end{equation}
For $d>2$ let $M$ be the smallest dyadic integer with all spatial spans strictly below $M$ and total time span strictly below $M^2$. Use all levels $r=1,2,\ldots,M$ doubling each time. The node weight is $r^{2-d}$. In the plane build separate trees in the access cells, using scales through $L$ and an additional unit root per cell. The internal grids \eqref{eq:label} still use the global minima, and are restricted to each cell. All planar weights are one.

For masses $w_i\ge0$, let $w(v)$ be their sum through a node, and let $a_v$ denote its weight. Then
\begin{equation}\label{eq:tree}
 \sum_v a_v w(v)^2\asymp w^\top K^a w .
\end{equation}
Common boxes at scale $r$ imply distance at most $r$, giving one inequality by summing the geometric series or counting logarithmic levels. Conversely pairs within $r$ are in equal or neighboring grid boxes. Bound products of neighboring masses by half the sum of their squares, with bounded degree. In $d>2$ sum $r^{2-d}\ind_{\rho\le r}$ over dyadic scales and absorb the tail beyond $M$ in the top node. In the plane the cell root covers the constant and the remaining sum through $L$ dominates the logarithm up to a constant. This argument works at seams.

\begin{samepage}
\begin{prop}[Integer prefixes]\label{prop:greedy}
For any finite rooted forest with nonnegative weights and repetitions allowed, let $F(n)$ be the minimum of $\sum_v a_v m_v^2$ for $n$ visits, where a visit follows a root-to-leaf path and $m_v$ counts visits through $v$. At each step inserting a path $i$ minimizing
\[
 \Delta_i=\sum_{v\in i}a_v(2m_v+1)
\]
attains $F(n)$ for every prefix. Every path selected by step $n$ has diagonal $\sum_{v\in i}a_v\le 3F(n)/n$.
\end{prop}
\end{samepage}

\begin{proof}
Fix a maximum budget $n$ and truncate every list of increments after $n$ terms. At a leaf the increments are $a_v(2k-1)$, nondecreasing in $k$. Given the children's nondecreasing streams, merge them in increasing order, respecting prefixes at ties. The first $k$ terms minimize the cost below the parent for $k$ units since they are feasible and are the $k$ smallest terms. The parent adds $a_vk^2$, hence adds $a_v(2k-1)$ to the $k$th merged increment. This again gives a nondecreasing stream and precisely the path rule, by induction. The common addition at a parent does not change which child offers the next minimum. At a tie any minimizing child can be used, since exchanging equal marginal costs in the merge leaves the cost of that prefix unchanged. A zero-weight root combines the forest. Duplicated paths may be treated as one leaf with tied choices.

The next increment dominates all previous increments, each of which dominated the corresponding diagonal. The average proposed increment from repeating each of the $n$ selected visits in turn is
\[
 \frac1n\sum_v a_v m_v(2m_v+1)\le \frac{3F(n)}n.
\]
The inequality uses $m_v\le m_v^2$ for integer counts. Apply the prefix argument through budget $n+1$. The next greedy increment is at most this average, proving the diagonal bound.
\end{proof}

The greedy assertion is also an instance of Grinberg and Petrov \cite[Theorems 8.6--8.7]{GP}. If $C_{ij}$ is shared path weight, then $C_{ij}\ge\min(C_{ik},C_{jk})$ by common prefixes. Item weights $-C_{ii}$ and pair distances $-2C_{ij}$ give weighted perimeter equal to negative cost. The diagonal estimate is useful even with ties. For disjoint paths of weights $2,2,2,2,6$, an optimum at budget five can include the last path, with cost $14$ and diagonal $6>2(14)/5$.

Put $e_n=F(n)/n^2$. By \eqref{eq:sample} and \eqref{eq:tree}, $e_n\lesssim D_n$ in the plane and $e_n\lesssim I(E)+1/n$ in higher dimensions. For the selected empirical measure $\widehat w$ we have $\widehat w^\top K^a\widehat w\le C e_n$ by \eqref{eq:tree}. In the plane the path diagonal is $2+\log_2 L\asymp\log t$. If $u$ is the maximum selected age, Proposition~\ref{prop:greedy} gives
\[
 D_n\le I(E_{\le u})+\frac{\log u}{n}
 \le \widehat w^\top K^a\widehat w+C\frac{F(n)}{n^2}\le C'e_n .
\]
Thus $e_n\asymp D_n$. The list itself supplies the cutoff $u$ for the comparator variance $s^2+\log u$. Above two dimensions use $\sigma=s$ since the extra $1/n$ is absorbed by $s^2/n$. The list is exactly optimal for the tree objective, and the resulting estimator attains the capped minimax order.

\subsection{Arithmetic specification and examples}

Use a nonempty finite ordered menu of pairs $(t_i,x_i)$, all $x_i\in\Z^d$ for the same $d\ge2$, with rational times and a positive integer budget. Reject inputs outside this domain. Convert any supplied finite binary floating-point time to the rational number it represents \emph{before} subtracting the minimum time. Digits lost before input cannot be recovered. Use mathematical floor division, arbitrary-size integers and exact rational comparisons throughout.

\begin{enumerate}[label=\arabic*.]
\item Compute $t_0,x_0$. For $d>2$ find $M$ by doubling from one while some spatial span is at least $M$ or the time span is at least $M^2$. Set $S=M^{d-2}$. In the plane require $t_0\ge16$ and set $M=S=1$.
\item For each index $i$ initialize an empty path, a null root label $b$ and $l=M$. In the plane double $l$ while $t_i\ge64l^2$, set $b=(l,(\lfloor x_{i,j}/l\rfloor)_j)$, and append a separate root key $b$ of integer weight one.
\item For each dyadic $r$ from one through $l$ append the key $(b,r,c_r(t_i,x_i))$ of integer weight $A_v=S/r^{d-2}$. In \eqref{eq:label}, for $t_i-t_0=P_i/Q_i$ with $Q_i>0$, the time entry is the integer quotient $\lfloor P_i/(Q_i r^2)\rfloor$. Distinguish root and grid keys.
\item Set all counts, total $C$ and peak $P_*$ to zero. For each of $n$ steps find the lexicographic minimum
\[
 (a,i)=\min_i\left(\sum_{v\in i} A_v(2m_v+1),\,i\right).
\]
Record visit $i$, increase each count on its path by one, add $a$ to $C$ and replace $P_*$ by $\max(P_*,\sum_{v\in i}A_v)$.
\item Return the list sorted by time and then site, and the fractions $C/(Sn^2)$ and $P_*/S$. The latter are the mean tree energy and largest selected diagonal. Keep insertion order separately if using the prefix property.
\end{enumerate}

For $d>2$ every $r$ divides $M$ and $A_v=(M/r)^{d-2}$ is integral. In the plane $A_v=1$ even if $r>M$. Thus comparison after scaling gives exactly the order of the true increments. A linear scan per step suffices. Binary64 alone can fail in two separate ways.

\begin{itemize}
\item At age 16 in dimension five use first coordinates $0,2^{19},2^{20}$ in that order and other coordinates zero. After selecting zero, the nearer path shares one extra node at radius $2^{20}$. Here $M=2^{21}$. At radius $2^{20}$ the two contributions are $3\cdot2^{-60}$ and $2^{-60}$, and all other contributions agree. In binary64 summation from fine to coarse, both are below half a unit in the last place of the same partial sum between one and two. The two candidates tie numerically despite the exact gap $2\cdot 2^{-60}$. Choosing the nearer one increases mean energy at budget two by $2^{-61}$.
\item For budget three take the planar menu
\[
 (16+2^{-48},(0,0)),\qquad(56,(1,0)),\qquad(56.25,(1,0)).
\]
All three inputs are exactly representable in binary64. The last two time labels on the unit grid are $39,40$ in rational arithmetic. In round-to-nearest binary64 with ties to even, $40-2^{-48}$ rounds to $40$, merging the two leaves. The exact tree has two roots, one with a single leaf and the other with two. After visits to the first two points, the third has marginal cost $3+1=4$ and either repeat costs $3+3=6$. Visiting all three once costs $(1+1+4+1+1)/9=8/9$ and is optimal. On the rounded tree all three next costs equal six. The stated tie order repeats the first visit, costing $10/9$ on the intended tree.
\end{itemize}

\begin{ex}[Unrestricted design and a small budget]\label{ex:old}
Offer $n$ distinct cells at age 16 and $n^4$ distinct cells at age $16L^2$, $L=2^n$, one point each. Take the box large enough for the margin. The diagonals are $2,n+2$ respectively. The minimizing probability for the tree without a visit constraint assigns young mass
\[
 \frac{n/2}{n/2+n^4/(n+2)}
\]
by inverse diagonal weighting. Independent sampling from it gives any young visit with probability $O(1/n)$. On an old-only list $I(S)\ge(1+n\log 2)/n$ by the diagonal. Two fixed levels a sufficiently small constant apart therefore yield constant-order risk by the exact-record test, also after averaging over these field-independent lists. The greedy design spends all $n$ visits on distinct young sites, attaining $e_n=2/n$ and risk of order $1/n$ at fixed $s$.
\end{ex}

\section{A score bound for queries in arbitrary time order}\label{sec:score}

In a harmonic box the adaptive converse has a direct verification. For a noisy analog prefix with covariance $C$, next variance $v$ and cross column $c$, the conditional mean has level coefficient $1-c^\top C^{-1}\mathbf1$ and the variance is $v-c^\top C^{-1}c$. At the same history the choices agree, so there is no further likelihood factor. The conditional relative entropy for a level shift $h$ is $h^2/2$ times the ratio of the squared coefficient to this variance. By block inversion these ratios telescope on each branch to $\mathbf1^\top C_{\rm list}^{-1}\mathbf1$. The fixed-list entropy bound and \eqref{eq:cutoff} control this by $C'/D_n$ before averaging. Electronics ensure invertibility even for repeats.

For nonlinear dynamics the list can itself convey information about the record. For example, suppose a reader repeats the first query exactly when the first noisy height is positive. At level zero, conditioning on a repeat weights the first height $z$ by a factor proportional to $\Phi(z/s)$. The free fixed-list bound cannot simply be applied under this weighting. A second problem arises if we try to translate just the realized list. A query at a late time can determine whether to look back at an earlier height, so the drift used to change that earlier height could depend on future noise. We control the score after selection directly. Related techniques include revealment of independent inputs in Dewan and Muirhead \cite[Propositions 1.20 and 2.1]{Dewan} and information bounds for selected deviations in Russo and Zou \cite[Proposition 2]{RZ}. A single height here can depend on all earlier driving sites.

\subsection{Differentiation and first visits}

Work in the finite planar box with centered trajectory $Z$, extending the end time if needed. Put $L_t=Db(Z_t)$, with rates $V''_{xy}(Z_y-Z_x)$. For an adapted zero-initial, zero-exterior displacement define
\[
 (\partial_t-L_t)v=g,\qquad S_v=2^{-1/2}\int g\cdot\dd B,
\]
where $g$ is progressive with deterministically bounded squared norm. For bounded smooth cylinder tests with bounded derivatives,
\begin{equation}\label{eq:ibp}
 \E[f(Z)S_v]=\E\sum_i \partial_i f(Z)\,v_i .
\end{equation}
Indeed add drift $\epsilon g$ to the equation, computing $g$ on the original trajectory. The difference quotient converges to $v$ by continuity and boundedness of the drift derivative and Gronwall, with a deterministic bound on the finite horizon. The density $\exp(-\epsilon S_v-\epsilon^2\|g\|_2^2/4)$ restores the free law. The energy bound gives exponential integrability for differentiation at zero. This proves \eqref{eq:ibp} without differentiating the control. By uniqueness on cylinder tests,
\begin{equation}\label{eq:outside}
 \E[S_v\mid Z\text{ off }U]=0
\end{equation}
for any deterministic region $U$ containing the displacement support. Indeed the right side of \eqref{eq:ibp} vanishes on every cylinder of exterior evaluations. The signed measure with density $S_v$ thus vanishes on their generated sigma field. The exterior may include the entire trajectory at times after $U$. Independent seed and electronic variables can be added to the conditioning.

Suppose a deterministic neighborhood contains $U$. Let $H_v$ indicate that a query ever enters that neighborhood. This can be decided using just the exterior trajectory and independent randomness, by simulating until the first such choice. Fix the seed of a bit procedure. For a branch $a$ the probability over electronics given $Z$ is a smooth function $f_a(Z+\theta)$ of the listed heights, by convolution with independent Gaussian densities, even for Borel bit rules. Repeated coordinates are evaluated on the diagonal after convolution. The choices at a fixed word do not vary with the level. Every first derivative of $f_a$ is bounded, since the corresponding derivative of a Gaussian density is integrable. For a family of displacements summing to one on the menu, the chain rule and \eqref{eq:ibp} give
\[
 p'_a(\theta)
 =\sum_v \E\bigl[ D f_a(Z+\theta)[v]\bigr]
 =\sum_v \E\bigl[f_a(Z+\theta) S_v\bigr].
\]
On a word missing the neighborhood of $v$ the corresponding directional derivative is zero, so that summand can be discarded in expectation. For a word entering it, $H_v=1$ on the branch. Restoring the electronic randomness gives
\begin{equation}\label{eq:branch}
 p'_a(\theta)=\E_\theta\left[\ind_{\{\text{branch }a\}}\sum_v H_v S_v\right].
\end{equation}
Fixed deterministic coefficients may be included in the sum and partition, and a component used on every branch can take $H_v\equiv1$. The identity is applied before selection. In particular $H_v$ is never placed inside an It\^o integral.

\subsection{What the local construction must provide}

At each of $m$ dyadic scales $r$ we will have patches indexed by $c$, with centers also denoted $c$, in bounded number per ball of radius $r$. Their displacements sum to the same specified direction on the menu at each scale. Write $S_c=\int k_c\cdot\dd B$, with normalization included. Assume the following properties, with constants independent of the menu.
\begin{enumerate}[label=(\roman*)]
\item The displacement, integrand support and trajectory needed to compute $S_c$ are contained in the ball of radius $Kr$ around $c$, for fixed $K\ge 8$. The integrand is progressive with $\|k_c\|_2^2\le C$ pathwise.
\item For $r\le R/2$ and patches $b,c$ at $R,r$ with $\rho(b,c)\le2KR$, there is $S_b^{(c)}$ measurable from the trajectory off a deterministic enclosure of the fine displacement. Write $S_b-S_b^{(c)}=\int e_{bc}\cdot\dd B$ with progressive integrands supported in the coarse $KR$ ball. For each fixed $b,r$ and arbitrary real coefficients,
\begin{equation}\label{eq:delete}
 \norm{\sum_{c:\rho(b,c)\le2KR} t_c e_{bc}}_2^2
 \le C(r/R)^\alpha\sum_c t_c^2 \quad\text{pathwise},\qquad \alpha>0 .
\end{equation}
\end{enumerate}
We take the enclosures inside the respective $Kr$ balls. Activate $c$ on the first query within $8Kr$ of its center. Write $D_r^{\rm vis}$ for the activated set, $H_c$ for membership and $Y_r=\sum_{c}H_c S_c$ at scale $r$.

\begin{lem}[Selection across scales]\label{lem:select}
For a fixed seed, at most $n$ point queries and ordered list entropy $h$ in nats,
\begin{equation}\label{eq:select}
 \E\left[\left(\frac1m\sum_r Y_r\right)^2\right]\le C(n+h)/m .
\end{equation}
\end{lem}

\begin{proof}
For a deterministic index let $X$ be a vector of $k$ stochastic integrals whose integrands satisfy $\|\sum_j t_j k_j\|_2^2\le V\sum_j t_j^2$ pathwise. The exponential martingale gives $\E e^{t\cdot X}\le e^{V|t|^2/2}$. Integrate over $t=G/\sqrt{2V}$ with $G$ an independent standard normal vector to obtain
\begin{equation}\label{eq:gaussmix}
 \E\exp\bigl(|X|^2/(4V)\bigr)\le 2^{k/2}.
\end{equation}
On any event of probability $p>0$, conditional Jensen bounds the conditional second moment by $4V[(k/2)\log 2+\log(1/p)]$. Thus vectors of dimension at most $Cn$ indexed by the possible lists have expected squared norm at the realized list at most $C'V(n+h)$. Selection need not be independent.

For two patches at scales $r\le R$ call them far if their centers have distance greater than $2KR$. Each score then uses only trajectory outside the other's displacement enclosure. Let $\sigma_b,\sigma_c$ be the first query indices entering the two activation balls, infinite if absent. For parallel queries fix their order before observing their returns. Give $b$ precedence if a single query enters both balls. Then
\[
 H_bH_c=\ind_{\{\sigma_b\le\sigma_c<\infty\}}
          +\ind_{\{\sigma_c<\sigma_b<\infty\}} .
\]
For the first event, simulate the procedure up to the choice at $\sigma_c$ or until it stops. Whether $b$ has been visited by that choice is known without reading the chosen value. All earlier queries missed the ball of $c$. Thus both this indicator and $S_b$ are measurable off the enclosure of $c$, after disclosing the independent randomness. By \eqref{eq:outside} their product has zero expectation against $S_c$. Reverse the roles for the second event. The selected cross moment vanishes even if the activation balls overlap. This ordering concerns the queries only. Their physical times can run backwards.

At a given scale there are at most $Cn$ active patches and near neighbors have bounded degree. Integrand overlap gives \eqref{eq:gaussmix} with $V=C$ for the vector of active scores indexed by a fixed list. Far cancellation and $2|ab|\le a^2+b^2$ give $\E Y_r^2\le C(n+h)$.

For near pairs with $r\le R/2$, fine activation implies coarse activation since $2KR+8Kr\le6KR<8KR$. Hence $H_b H_c=H_c$ even if $b$ was visited earlier in the query sequence. The product $H_c S_b^{(c)}$ is measurable off the fine enclosure with independent randomness. Thus
\[
 \E Y_RY_r=\sum_{b,c\ {\rm near}}\E[H_c S_c(S_b-S_b^{(c)})].
\]
Index the two vectors on the right by the active fine patches and their boundedly many coarse neighbors. For a deterministic such list the score vector has $V=C$, and the difference vector has $V=C(r/R)^\alpha$ by \eqref{eq:delete} and bounded overlap in $b$. Indeed each $S_c$ occurs a bounded number of times. For the errors first sum within each $b$ in \eqref{eq:delete}, then use the bounded number of coarse $KR$-balls covering any given integration point. Thus
\begin{align*}
 \E\sum_{b,c\ {\rm near}}H_c S_c^2&\le C(n+h),\\
 \E\sum_{b,c\ {\rm near}}H_c (S_b-S_b^{(c)})^2&\le C(n+h)(r/R)^\alpha .
\end{align*}
Each line uses the entropy of the list just once for the entire vector. Cauchy--Schwarz bounds the cross moment by $C(n+h)(r/R)^{\alpha/2}$ in absolute value. For each $R$ the sum of the geometric factors over $r<R$ is bounded. The second moment of the sum over scales is therefore at most $Cm(n+h)$, proving \eqref{eq:select}.
\end{proof}

\section{Local displacements and deletion of a smaller region}\label{sec:deletion}

We now construct the patches for the plane. All estimates on the equations in this section are deterministic once the trajectory is fixed. The difficulty is that replacing coefficients can change which sites touch an obstacle. We use a power reaction with a small extra term so the change of source at contact stays small while absorption at the last lattice scale remains effective.

\subsection{Extinction and successive colors}

At scale $R$ take grid boxes of side $R$ and duration $R^2$ meeting the target portion of the menu. Use lower corners as centers. Color periodically with a fixed number $q$ of colors so that closed balls of radius $8R$ in one color have gaps at least $4R$ (for example use residues of all grid indices modulo $1024$). We will use scales small enough that the enlarged regions are interior and above time zero. Extend the dynamics past the last test when necessary. Fix $0<p<1$ sufficiently close to one depending on $q$, as specified below. Define
\[
 d_p=\frac{2}{1-p},\qquad \epsilon=R^{-p d_p},\qquad
 F(s)=H R^{-2}(s^p+\epsilon)\quad(0\le s\le1)
\]
with $H$ a sufficiently large constant. Extend the argument by clipping to $[0,1]$.

\begin{lem}[Local extinction]\label{lem:extinct}
Suppose $0\le w\le1$ is absolutely continuous at each site and satisfies $(\partial_t-L_t)w\le-F(w)$ almost everywhere on its positive set in $Q_R(z)$. Then $w(z)=0$. The unit cylinder includes all neighbors of its center.
\end{lem}

\begin{proof}
Descend dyadically from $l=R$ with supremum target $M=(l/R)^{d_p}$ on $Q_l(z)$. Put $\gamma=2^{-d_p}$. For $l\ge2$, above $a=\gamma M/2$ the sink is at least $m_0=HR^{-2}a^p$. Use the stopping argument of \eqref{eq:growth} starting in the half cylinder and stopping at level $a$, spatial displacement $l/2$ or time
\[
 M/m_0=(2/\gamma)^p l^2/H .
\]
Choose $H$ so time fits and the exit probability is at most $\gamma/2$. Only spatial exit can give positive stopped surplus after subtracting the accumulated sink. Hence the half-cylinder supremum is at most $a+M\gamma/2=\gamma M$. At $l=1$, neighboring values are at most $R^{-d_p}$ and $R^{-2}\epsilon=R^{-d_p}$. Wherever positive the central derivative is at most $(4\Lambda-H)R^{-d_p}$. For $H>4\Lambda+1$ a positive top value contradicts the bound on the previous unit interval by running back. This proves extinction.
\end{proof}

Start with $U^0=0$. For color $j$ put $P=U^{j-1}$ and denote actual sources by $G_U=(\partial_t-L_t)U$. Construct $U=U^j$ from zero initial and exterior values as follows.
\begin{itemize}
\item In the union of radius-$3R$ balls of the current color propose source $F(1-U)$ with downward reflection at one.
\item Elsewhere propose $G_P-F(U-P)$ with upward reflection at $P$.
\end{itemize}
Inductively,
\begin{equation}\label{eq:colors}
 0\le P\le U\le1,\qquad |G_U|\le C_jR^{-2},\qquad G_U\le F(1-U).
\end{equation}
Indeed in the inner region $P$ is a subsolution by the last inductive inequality. In the outer region one is a supersolution by the same inequality and the nonpositive boundary drift at the constant upper barrier. The other two sides follow from the obstacles. Formally test violations by the positive parts of $P-U$ and $U-1$. The flux terms are dissipative, and on the violating sites reflection cannot increase the violation. At inner contact $G_U=-L_tU\in[0,F(0)]$ almost everywhere. At outer contact $G_U-G_P=-L_t(U-P)\in[-F(0),0]$. Off outer contact use $(1-P)^p\le(1-U)^p+(U-P)^p$. This proves \eqref{eq:colors}. In particular either reflection alters the proposed source by at most $H\epsilon/R^2$.

For existence solve between the finitely many times at which regions switch. Approximate the clipped power uniformly by nondecreasing Lipschitz functions. Apply the running excess construction of Lemma~\ref{lem:control} for upper barriers and the running deficit relative to the moving path $P$ for lower barriers. For a given barrier the maps are 2-Lipschitz, so short-interval iteration works. Uniform value bounds follow by Gronwall from bounded proposed sources and bounded barriers, and time-Lipschitz bounds follow from the drift bound and barrier speeds. A uniformly convergent subsequence solves the reflected equation by continuity of the maps. Comparison as above makes the limiting values feasible at the next switch. Pass to the limit before restarting. For fixed $P$ the difference of two solutions tested against itself has nonpositive contributions from flux, monotone reaction and reflection, giving uniqueness. For measurability one can take a fixed approximating sequence. Iteration gives adapted paths for every approximation, and uniqueness forces the entire sequence to converge on each interval. Backward time differences give progressive versions of the derivatives almost everywhere, hence of the sources. All switch times are deterministic.

On each target box of the current color, Lemma~\ref{lem:extinct} applied to $1-U$ gives $U=1$, since the backward $R$-cylinders fit the inner region. For $U-P$ the lemma applies outside whenever the cylinder misses that region, using zero extension before the initial time if needed. Thus $U-P$ vanishes beyond $5R$ from all current centers. Near the exterior the zero extension works as well since the inequality is required only at positive sites. Cut the difference into pieces $v_b$ on the disjoint radius-$6R$ balls. There is a one-edge collar even at $R=1$, and time cuts are made where the difference already vanishes. Consequently the source $g_b$ is $G_U-G_P$ on the cut and zero elsewhere. We obtain
\[
 \sum_b v_b=1\ \text{on the target},\qquad
 |g_b|\le C R^{-2},\qquad \|g_b\|_2^2\le C .
\]
The sum is over all colors and uses monotonicity in the color index.

We detail why solving on the whole box has not introduced a dependence on distant rates. In the radius-$8R$ ball about $b$, the increment $w=U-P$ has zero lateral and initial data. No other center of this color contributes there. On the inner region the proposed source for $w$ is $F(1-P-w)-G_P$, with upper barrier $1-P$. Outside it the proposed source is $-F(w)$, with lower barrier zero. Given $P,G_P$ on this ball, uniqueness for this local equation follows by testing the difference exactly as above.

Both $P$ and $G_P$ telescope into pieces and their sources from strictly earlier colors. Keep every earlier center whose radius-$8R$ ball meets the required ball, allowing one extra edge, and repeat the rule for each center kept. Each step adds only boundedly many centers and decreases the color index. Inducting back up this finite collection, omitted earlier increments and their sources vanish on each region where they would be needed. Hence running the construction on this subcollection with its original color indices gives exactly $v_b,g_b$. The collection is determined by the grid and colors alone, so it works for every replacement of the rates below.

Choose $K$ after $q$ so the resulting balls and their one-edge collars fit within $KR$ of $b$. The trajectory there determines the rates and recovers the driving increments by $\sqrt2\dd B=\dd Z-b(Z)\dd t$. The score is measurable there by the predictable step approximation detailed below. This proves property (i).

A deterministic absolutely continuous multiplier $0\le\phi\le1$, $|\phi'|\le C/R^2$, replaces $v_b,g_b$ by $\phi v_b,\phi g_b+\phi' v_b$. All support and size statements persist. This will allow an overlap in age between two controls.

\subsection{Deletion and time order}

Fix a coarse center $b$ at scale $R$, a fine scale $r\le R/2$ and $\tau=r/R$. For each near fine center $c$ replace by $\lambda$ every rate on an edge with either endpoint in its radius-$6r$ ball at the time in question. Recompute the coarse construction and omit from its score integral the radius-$7r$ ball of $c$. Call the result $S_b^{(c)}$. The replacement includes edges crossing the boundary of the smaller ball. Hence all rates used can be computed without heights inside it. Write $k_b^{[c]}$ for the recomputed integrand before omission and $O_c=\{z:\rho(z,c)\le7r\}$. Thus
\[
 S_b^{(c)}=\int \ind_{O_c^{\complement}} k_b^{[c]}\cdot\dd B,\qquad
 e_{bc}=\ind_{O_c}k_b+\ind_{O_c^{\complement}}(k_b-k_b^{[c]}).
\]
Here $\ind_{O_c^{\complement}}=1-\ind_{O_c}$. At a retained point every neighbor at that time is outside the closed $6r$ ball, since $7r-1\ge6r$. The reconstructed driving increments there therefore use only exterior heights. The actual fine displacement is supported within $5r$, so the $6r$ ball is an admissible deterministic enclosure for \eqref{eq:outside}.

More explicitly, for each spatial integration site split the retained times into the intervals on either side of the omitted times. On each such deterministic interval $[a,b']$ use a uniform subdivision $t_i$ of mesh $\Delta$. On $(t_i,t_{i+1}]$ use $\Delta^{-1}\int_{t_{i-1}}^{t_i} k_b^{[c]}(x,s)\dd s$ for $i\ge1$, and zero on the first step. These averages can be computed from the exterior trajectory up to $t_i$. Translational continuity in $L^2$ and Jensen give mean-square convergence of the integrands, so It\^o isometry gives convergence of the sums. Their limit is measurable in the completed exterior sigma field. No Brownian difference is taken across a missing interval. The recomputation uses the actual exterior trajectory at all available times and is adapted in physical time. Its later inputs may have been influenced by the deleted region. Exterior measurability, as required by \eqref{eq:outside}, is sufficient. This separation of the two time orders permits arbitrary rearrangement of queries.

For omitted portions of the original integrands, bounded overlap in $c$, volume $O(r^4)$ and the $CR^{-2}$ bound give
\[
 \norm{\sum_c t_c\ind_{\{\rho(\cdot,c)\le7r\}} k_b}_2^2
       \le C\tau^4\sum_c t_c^2 .
\]
Summing the squared norms without the coefficients could lose this gain. On retained portions we will prove smallness even for the sum of squared changes.

\subsection{Stability of the recomputed sources}

Restrict the coarse construction to the common subcollection established above, retaining original colors. All stages now live in a region of volume $O(R^4)$ on an interval of length $O(R^2)$, by extinction and locality, uniformly over the replacements. Use a time interval containing these supports and starting from zero. At a fixed stage multiply the original equation by $U$ and sum in space. The initial term is zero, the terminal squared norm is nonnegative, and $|\int\sum_x U G_U\dd t|\le C R^4 R^{-2}$ by \eqref{eq:colors}. Summation by parts and ellipticity give
\begin{equation}\label{eq:grad}
 \int\sum_e |\nabla_e U|^2\dd t\le C R^2 .
\end{equation}
Write $\delta_c$ for replaced minus original, using the respective operators for the two actual sources. There are at most $C\tau^{-4}$ near fine centers. Define
\[
 A_j=R^{-4}\sum_c\|\delta_c U^j\|_2^2,\qquad
 B_j=\sum_c\|\delta_c G_{U^j}\|_2^2 .
\]
With $A_0=B_0=0$ we claim
\begin{align}
 A_j&\le C\bigl[\tau^2(1+|\log\tau|)+B_{j-1}
       +\tau^{-4(1-p)} A_{j-1}^p+\tau^{-4}\epsilon^2\bigr],
       \label{eq:A}\\
 B_j&\le C\bigl[B_{j-1}+\tau^{-4(1-p)}(A_j^p+A_{j-1}^p)
                         +\tau^{-4}\epsilon^2\bigr].\label{eq:B}
\end{align}

For \eqref{eq:B} the proposed reactions are $p$-H\"older with constant $C/R^2$ in both states and reflection changes each by at most $H\epsilon/R^2$. Integrate squared differences on the joint region over all $c$, of volume $O(R^4\tau^{-4})$. For instance
\[
 R^{-4}\sum_c\int|\delta_c U^j|^{2p}
 \le C R^{-4}(R^4\tau^{-4})^{1-p}(R^4 A_j)^p .
\]
This gives exactly the powers in \eqref{eq:B}.

For \eqref{eq:A} take the negative secant of the proposed reaction in the current state, with replaced previous state held fixed. Denote it by $\kappa\ge0$ (zero at equal values). Writing $w=\delta_c U^j$ and $U=U^j$, we have
\begin{align*}
 (\partial_t-L^{(c)}+\kappa)w&=\operatorname{div} f_c+d_c,
 & f_c&=(a^{(c)}-a)\nabla U,\\
 |d_c|&\le|\delta_c G_P|+C R^{-2}(|\delta_c P|^p+\epsilon)
\end{align*}
on the working region, with $d_c=0$ outside. Divergence is the negative adjoint of gradient, so $(L^{(c)}-L)U=\operatorname{div}f_c$. The term $d_c$ includes the change of the previous state at fixed current state and the two reflection corrections. To truncate $\kappa$ at $N$, add $-(\kappa-N)_+w$ to the right. This error tends to zero in $L^2$ for each finite configuration by $\kappa |w|\le CR^{-2}|w|^p$. All bounds below are uniform in the truncation. By spatial $\ell^2$ contraction and time convolution on the working interval, the $d_c$ contribution has space-time norm at most $CR^2\|d_c\|_2$. The last three terms of \eqref{eq:A} follow as in \eqref{eq:B}.

For the divergence input alone let $v$ denote the zero-initial solution and put $E_c=\|f_c\|_2^2$. The forcing lasts $O(r^2)$ on edges within $O(r)$ of $x_c$. During this interval,
\begin{equation}\label{eq:weighted}
 \sum_x e^{2|x-x_c|_\infty/r}|v_x|^2\le C E_c.
\end{equation}
In fact let $m_x=e^{|x-x_c|_\infty/r}$ and test against $m^2v$. On each edge
\[
 \nabla v\,\nabla(m^2v)=|\nabla(mv)|^2-v_xv_y|\nabla m|^2,\qquad
 |\nabla m|\le C m_x/r .
\]
The killing term is dissipative. On forced edges $m$ is bounded, so expanding $\nabla(m^2v)$ and applying Young's inequality absorbs half the weighted gradient term and leaves
\[
 \frac{\mathrm{d}}{\mathrm{d}t}\|mv\|_{2,x}^2
 \le Cr^{-2}\|mv\|_{2,x}^2+C\|f_c\|_{2,x}^2.
\]
Gronwall gives \eqref{eq:weighted}. At the end $\|v\|_{1,x}\le Cr\sqrt{E_c}$ since $\sum_x m_x^{-2}\le Cr^2$. After a further time $s$, positivity and domination in absolute value by the heat evolution of the absolute initial data give
\[
 \|v\|_{2,x}^2\le C E_c\min\{1,r^2/(1+s)\}.
\]
Use $\ell^2$ contraction for the first term, and $\ell^1$ contraction times the $\ell^1$ to $\ell^\infty$ estimate \eqref{eq:heat} for the second. Integration through the working interval gives
$\|v\|_2^2\le Cr^2(1+\log(R/r))E_c$. The modified edge regions have bounded overlap, so \eqref{eq:grad} gives $\sum_c E_c\le C R^2$. After multiplication by $R^{-4}$ this proves the first term of \eqref{eq:A}.

Since $r\ge1$, $\tau^{-4}\epsilon^2\le\tau^{2p d_p-4}$. Choose $p$ so close to one that $2p d_p-4>1$ and $\alpha=5p^{2q}-4>0$. Start with exponent one, using $\tau^2(1+|\log\tau|)\lesssim\tau$. Each successive line of \eqref{eq:A}--\eqref{eq:B} decreases the available exponent at worst by the map $x\mapsto px-4(1-p)$. After at most $2q$ lines the exponent is at least $\alpha$. Thus $A_j+B_j\le C\tau^\alpha$. Taking differences of successive colors on the fixed coarse cut gives the same bound on the sum of squared source changes. More explicitly, for a piece of color $j$ the cut is deterministic, and
\[
 \sum_c\|k_b^{[c]}-k_b\|_2^2
 \le C\bigl(B_j+B_{j-1}+A_j+A_{j-1}\bigr)
 \le C'\tau^\alpha .
\]
The two $A$ terms cover $\phi'\delta_c v_b$ since $|\phi'|\le C R^{-2}$. Restricting each summand to its retained region can only decrease this sum. Cauchy--Schwarz over $c$ now bounds the squared norm of the retained linear combination by $C'\tau^\alpha\sum_c t_c^2$. Adding the overlap estimate for the omitted portions proves \eqref{eq:delete}. No quantitative modulus of continuity of the curvatures enters this step.

\section{Completing the adaptive converse}\label{sec:complete}

If $nD_n$ is at most a sufficiently large fixed constant, $s\ge1/2$ makes the electronic floor sufficient. Otherwise set
\[
 u=\min\{T,\exp(nD_n/2)\}.
\]
Then $u\ge16$ and $I(E_{\le u})\ge D_n-(\log u)/n\ge D_n/2$ by \eqref{eq:cutoff}. Use Lemma~\ref{lem:control} for the linearized rates on the early set $E_{\le u}$ to obtain $v_0$ with squared source cost at most $C/D_n$. Take zero for an empty set. When $u=T$ its score alone represents the derivative and has second moment at most $C/D_n$.

Otherwise let $\phi$ rise linearly from zero at $u/2$ to one at $u$, constant off this interval. Use $(1-\phi)v_0$ for the early displacement. For a nonempty early set ending before $u$, continue $v_0$ by the homogeneous evolution through $u$ and set $g_0=0$ on this continuation. Spatial contraction gives $\|v_0(t)\|_{2,x}\le\int_0^t\|g_0(a)\|_{2,x}\dd a$, so
\[
 \|(1-\phi)g_0-\phi'v_0\|_2
 \le\|g_0\|_2+\frac{2}{u}\|v_0\|_{L^2([0,u]\times\text{box})}
 \le3\|g_0\|_2 .
\]
The product displacement vanishes from $u$ onwards. For each dyadic $1\le R\le c\sqrt u$ cover the menu above $u/2$ by the patches of Section~\ref{sec:deletion} and multiply by $\phi$. Choose $c$ after $K$, so the enlarged regions fit above time zero and inside the box. Indeed their spatial reach from any covered point is at most $(8K+2)R$ and their time reach at most $(8K+2)^2R^2$. The upper time end can be extended freely. In this case $u<T$, so $\log u=nD_n/2$. The number of scales is $m=1+\lfloor\log_2(c\sqrt u)\rfloor\asymp nD_n$ for the chosen large threshold on $nD_n$, and $|\phi'|\lesssim R^{-2}$.

The averaged late displacement equals $\phi$ on the menu, including the overlap where the early one equals $1-\phi$. Below $u/2$ only the early one acts. At a fixed seed the possible stopping words are prefix-free and have length at most $n$. Padding to length $n$ shows that there are at most $2^n$ lists, so the conditional list entropy is at most $n\log 2$. By Lemma~\ref{lem:select} the averaged activated late score has second moment at most $Cn/m\le C'/D_n$. The unselected early score costs at most $C/D_n$ by It\^o isometry. By \eqref{eq:branch} and conditional Jensen, their sum therefore gives
\[
 \sum_{a:p_a>0}(p'_a)^2/p_a\le C/D_n .
\]
Null branches are null at every level by strict positivity of the Gaussian electronic densities. At each level $\sum_a|p'_a|\le(\sum_a (p'_a)^2/p_a)^{1/2}$ by Cauchy--Schwarz on the nonnull branches. Integrating in the level and dividing by two gives total variation at most $C|h|/\sqrt{D_n}$, also after averaging over a disclosed seed. Test with separation $c(1\wedge\sqrt{D_n})$ and combine with the electronic floor. This proves \eqref{eq:risk}.

\subsection{Compact menus and infinite volume}

For an exact compact record take increasing finite restrictions dense within each occupied access cell, including its portion of any grid seam assigned to it. For \eqref{eq:power} ordinary density suffices. The finite energies decrease to the stated infimum by continuity within cells and finite-support approximation. The increasing coordinate sigma fields generate the record by path continuity, so relative entropy increases to the full entropy (apply the variational formula to bounded conditional approximations). This proves the box entropy assertion. The upper designs need only finitely many points. For an adaptive bit tree at fixed seed there are only finitely many possible queries. If $nD_n$ for the full menu is large, every such finite menu has at least that cutoff cost after multiplication by $n$, so the uniform variation test passes through the seed average. Otherwise use the electronic bound directly.

For fixed finite records in expanding boxes the convergence in Section~\ref{sec:limit} and the flat-start approximation give the entropy upper bound by lower semicontinuity in both laws, directly from the bounded continuous test formula. The reverse bound follows from the limiting moment estimates. For any fixed seed and finite word the branch probability converges by Gaussian smoothing, since it is a bounded continuous function integrated against a finite record law. The uniform variation test therefore passes to the lattice, then through the seed average by dominated convergence. This completes Theorems~\ref{thm:main} and \ref{thm:kl}.

\subsection{An information bound for exact panels}

A related converse explains the role of the bits in steering. In the finite planar box let the reader choose from a finite family of nonempty compact panels satisfying the planar age and clearance assumptions. Each query returns the entire exact restriction to the chosen panel. Allow Borel processing, an independent seed and a bounded number of queries. For a fixed procedure let $\cR_{\rm panel}$ be the infimum over decoders of its worst squared risk. Write $t_{\min}$ for the earliest time in the union. Use the patches of Section~\ref{sec:deletion} for the whole union with multiplier one on the dyadic scales $1\le r\le c\sqrt{t_{\min}}$, assuming at least one such scale. Activate a patch if a chosen panel meets its activation ball. Let $B_r>0$ satisfy, uniformly in level,
\[
 B_r\ge \E_\theta |D_r^{\rm vis}|+
           \mathsf I_\theta(D_r^{\rm vis};Z),\qquad W=\sum_r B_r^{-1},
\]
where $\mathsf I$ is mutual information with the entire centered trajectory used in the scores. For transcript laws $Q_\theta$, including the seed,
\begin{equation}\label{eq:panel}
 \|Q_{\theta+h}-Q_\theta\|_{\TV}\le C |h|/\sqrt W,\qquad
 \cR_{\rm panel}\ge c(1\wedge W).
\end{equation}

Indeed in \eqref{eq:gaussmix} for each fixed activated set $d$ use the entropy inequality with the conditional trajectory law given $D_r^{\rm vis}=d$. All the relevant scores are trajectory measurable. The squared vector cost is bounded by $CV$ times $|d|$ plus $CV$ times that conditional relative entropy against the free law. Average to obtain $CV B_r$. Only the finer set indexes both vectors in the cross term. First visits are decided before seeing the panel entering a neighborhood, even when several neighborhoods are entered together. The same cancellations thus give
\[
 \E Y_r^2\lesssim B_r,\qquad |\E Y_RY_r|\lesssim B_r(r/R)^{\alpha/2}\quad(r<R).
\]
With $w_r=B_r^{-1}/W$, $S=\sum_r w_rY_r$ has second moment $O(1/W)$ since the weighted cross bound is $C(r/R)^{\alpha/2}/(W^2 B_R)$.

For a deterministic ordered list form $S_{\rm list}$ using exactly the activations of that list. Its weighted displacement equals one on the list. Integrating \eqref{eq:ibp} for a cylinder test there gives
\[
 \E f(Z+\theta+h)-\E f(Z+\theta)
   =\int_\theta^{\theta+h}\E[f(Z+a) S_{\rm list}]\dd a .
\]
These are finite signed measures on the restrictions and agree on cylinders, hence on Borel tests by separability and continuity. For each seed insert the indicator of compatibility with that list times any transcript event, then sum over lists and average seeds. The integrand now uses the realized $S$ at level $a$. Cauchy--Schwarz and testing prove \eqref{eq:panel}. Taking an infimum over procedures preserves this lower bound whenever the same $B_r$ work for all of them. It supplies no matching design for arbitrary panels or unrestricted nonlinear analog steering.

\section{The geometry of persistence}\label{sec:geom}

We now work at level zero under \eqref{eq:secant}. For the stationary result first use a finite flat start sufficiently far back on the full lattice. The transfer to the stationary law is given in Section~\ref{sec:tails}. We treat compact records directly. All suprema are measurable by continuity and separability, also on half-open pieces.

\subsection{A common convex problem}

In the plane allow more generally $R=2^{\lfloor\delta k\rfloor}$, $0<\delta\le1/2$. Theorem~\ref{thm:plane} takes $\delta=1/2$. We track uniformity as $\delta$ decreases for the detector. Above two dimensions use the site and unit-time pieces of Theorem~\ref{thm:stat}, with $J_g=1$ and $b_g=1$. Put $s_g=\sqrt{J_g}$ in both cases. Choose one $z_g\in E_g$ per piece.

Define vectors $\psi_g$ in a real Hilbert space. In the plane use the indicators of the ancestor paths in the Euclidean space of all nodes. Above two dimensions use $\psi_g=q_{z_g}$ on the whole space-time axis, even when the physical equation has a finite start. Denote their Gram matrix by $G$, and put
\begin{equation}\label{eq:Q}
 Q(p)=p^\top Gp,\qquad (\evalmap u)_g=\ip{\psi_g}{u}.
\end{equation}
In the plane $Q(p)=\sum_v p(v)^2$, where $p(v)$ is the sum of descendant masses, and $G_{gg'}$ counts common ancestors. In higher dimensions $G_{gg'}\asymp K_{gg'}$ by \eqref{eq:gram}. In either case $G$ has nonnegative entries and $G_{gg}\asymp J_g$, uniformly in $\delta$.

For any vector $a\ge0$,
\begin{equation}\label{eq:dual}
 \cC(a)=\min_{\evalmap u\ge a}\|u\|^2
       =\sup_{p\ge0,\ p\ne0}\frac{(p\cdot a)^2}{Q(p)} .
\end{equation}
Indeed Cauchy--Schwarz gives the lower bound. Maximize $2p\cdot a-Q(p)$ over $p\ge0$ using coercivity from the diagonal. Then $Gp\ge a$ with equality on the support, so $u=\sum p_g\psi_g$ works and $\|u\|^2=Q(p)=p\cdot a$. The zero case is immediate.

Use the program
\begin{equation}\label{eq:V}
 V=\min_{\evalmap u\ge b}\{\|u\|^2+f(\evalmap u)\},\qquad
 f(h)=\sum_g e^{-h_g^2/J_g}.
\end{equation}
Orthogonal projection onto the finite span of the $\psi_g$ preserves the evaluations and can only decrease the norm. In the plane negative node increments can be clipped to zero, decreasing cost, so this is exactly \eqref{eq:plane} for the chosen grid. Convexity holds on $h\ge b\ge s$. The minimum is attained by coercivity. In both cases $V\gtrsim1$ by any one constraint and the diagonal.

For $d>2$ this program is comparable to the unconstrained infimum in \eqref{eq:stat}. Given a feasible $u$, use \eqref{eq:dual} for $\evalmap u$ to get $p\ge0$ with $Gp\ge \evalmap u$ and $Q(p)\le\|u\|^2$. A fixed multiple of $p$ in \eqref{eq:stat} suffices by entrywise comparison. Conversely, given $a\ge0$ in \eqref{eq:stat}, take a fixed multiple of $\sum a_g\psi_g$ so its evaluations dominate $Ka$ at cost $O(a^\top K a)$. Impose additionally the floor one on indices with $(Ka)_g<1$ by adding the minimizer in \eqref{eq:dual} for their indicator. Its squared cost is at most a constant times their number by diagonal domination on positive vectors and Cauchy--Schwarz. Their number is paid by the penalty, and the added evaluations are nonnegative. Bounding the squared sum by twice the sum of squares proves the comparison. No definiteness of $K$ is required.

\subsection{Joint response and a deterministic lift}\label{sec:lift}

For each $p\ge0$ we have the response bound
\begin{equation}\label{eq:joint}
 \sup_{y_g\in E_g}\norm{\sum_g p_g H_{y_g}}_2^2
       \le C Q(p).
\end{equation}
With $G$ from \eqref{eq:Q} there is also a deterministic input $F_p\ge0$ such that
\begin{equation}\label{eq:lift}
 \|F_p\|_2^2\le C Q(p),\qquad
 Z_z(W+F_p)-Z_z(W)\ge (Gp)_g \quad(z\in E_g).
\end{equation}
Here $W+F_p$ means translation of white noise. The inequality is simultaneous over all pieces. In particular any prescribed lift $a\ge0$ can be achieved for squared cost at most $C\cC(a)$. All constants here are uniform for $0<\delta\le1/2$.

For $d>2$, moving a representative by at most one in $\rho$ changes $q_{z_g}$ by at most a fixed factor. Thus \eqref{eq:joint} follows from \eqref{eq:gram}. Use $F_p=C_1\sum_g p_g q_{z_g}$ restricted to the available time interval. For receiver $z$ and source $z_{g'}$, set $r=1+\rho(z,z_{g'})$. At backward lags in $[\eta r^2/2,\eta r^2]$ the ball of radius $r$ about the receiver has row mass at least $1/2$, and on it $q_{z_{g'}}\gtrsim r^{-d}$. This gives $c r^{2-d}$ per unit charge. Take the initial time at least $4(1+\diam_\rho E)^2$ before the earliest test. Positivity lets us use these estimates separately for every source in the same frozen evolution, proving \eqref{eq:lift}.

In the plane apply the product calculation of Section~\ref{sec:products} with $\beta=1$. Up to a fixed additive constant, the logarithmic term in a band is bounded by a constant times
\[
 \sum_{r=R,2R,\ldots,L}\ind_{\{\rho(y_g,y_{g'})\le r\}},
\]
since even for separation below $R$ at least half the levels remain. At each scale neighboring boxes suffice and their mass products are charged to squared masses at that scale. The constant for nearby roots and the spatial exponential tail are paid by root masses squared. The cross-band calculation is unchanged. This proves \eqref{eq:joint} uniformly in the choice of every $y_g$.

For the lift take $F_p=C_1\sum p_g\widetilde q_g$, on available sites and times, where
\[
 \widetilde q_g(y,s)=(1+\rho(z_g,(y,s)))^{-2}
    \ind_{\{\rho(z_g,(y,s))\le 3L,\ L^2/2\le s\le4L^2\}} .
\]
The squared norm bound follows from the cut shell estimate, the preceding neighboring-box argument and bounded overlap across bands. For a receiving point in $g$ and an ancestor at radius $r$, take lags $[\eta r^2/2,\eta r^2]$ and spatial ball of radius $r$ there, with fixed small $\eta$. Every representative below that ancestor contributes a kernel at least $cr^{-2}$ throughout this region by the cutoff and triangle inequality. The ball lies inside the margin, so the row mass bound gives a rise at least $c C_1 p(v)$ from that band. The lag bands are disjoint at successive radii. Summing over the ancestors proves \eqref{eq:lift}.

It follows from \eqref{eq:joint} that a sum with weights $p_g\ge0$ of the deficits
\[
 Y_g=\sup_{z\in E_g}(-Z_z)_+
\]
has squared input Lipschitz constant at most $C Q(p)$. In fact for each given change of input, bound the change in each deficit by the supremum absolute response there and take near maximizers separately. The uniform choice in \eqref{eq:joint} then allows Cauchy--Schwarz. This also works for a sum of representative heights or their positive parts.

\subsection{Moving one endpoint}

In the plane, given at least $R^2/2$ fresh past time, an endpoint can be lowered by any $h>0$ at deterministic squared cost
\begin{equation}\label{eq:pulse}
 C h^2/(1+\log R)\le C_\delta h^2/J_g .
\end{equation}
Use negative input of magnitude $C_1 h/[(1+\log R)r^2]$ on the preceding lag bands and balls for dyadic $1\le r\le R$. Each band has volume $O(r^4)$ and delivers at least $c C_1 h/(1+\log R)$ by the row mass estimate. For an unconditional endpoint one can instead use $r\le L$, giving $Ch^2/J_g$ uniformly in $\delta$. In higher dimensions a pulse on the target site over its last half unit achieves the same order with $J_g=1$ by the no-jump probability. These estimates hold after any fixed past with the indicated clearance.

By symmetry the free probability of an endpoint being nonpositive is at least half. Depress by $s_g$ and use \eqref{eq:shift} to obtain
\begin{equation}\label{eq:baseline}
 \E[(-Z_{z_g})_+]=\E[(Z_{z_g})_+]\gtrsim s_g
\end{equation}
uniformly. For $d>2$ also $\E Y_g\lesssim1$, since the absolute supremum on a unit window is bounded by the initial absolute height, the time integral of the absolute drift and the Brownian supremum. The marginal moment bounds apply to the site and all its neighbors. A remote start may always be taken before the entire first window.

\section{Excursions inside a planar leaf}\label{sec:width}

We prove, uniformly for the above planar grids,
\begin{equation}\label{eq:width}
 \E Y_g\asymp \sqrt{J_g}+\gamma_2(S_g,d_*).
\end{equation}
The input is Gaussian, while the maxima are taken over nonlinear functions of it. For comparison, Nourdin, Peccati and Viens \cite[Theorem 2.1, (2.5)--(2.6)]{NPV} use a Wiener-space increment order that is stronger than a comparison of variances. We prove the lower estimate directly by exchanging two Gaussian coordinates.

\subsection{Cancellation on the old part of the noise}

For $z,z'$ let $D=1+\rho(z,z')$. The squared input Lipschitz constant of $Z_z-Z_{z'}$ is at most $C(1+\log D)$ for planar observations. To see why cancellation is available, subtract the two response rows of the \emph{same} secant evolution. Within lag $C_0D^2$ of the later observation, integration of the two separate squared envelopes suffices. On older noise, at lag $\tau$ from the later point $(x,t)$, we use
\begin{equation}\label{eq:old}
 |P_{t,s}(x,y)-P_{t',s}(x',y)|
 \le C\tau^{-1}(D/\sqrt\tau)^\alpha
             e^{-c|x-y|_\infty/\sqrt\tau},\qquad \tau\ge C_0D^2 ,
\end{equation}
for some $\alpha>0$, unrelated to \eqref{eq:delete}. This also follows from interior parabolic H\"older estimates for the kernel column, as in Armstrong and Dario \cite[Proposition 2.4, (2.17)]{AD}. We include a walk proof to specify the boundary loss.

First extend the rates to full space. Compare the two walks at common times $u_j=4^jD^2$ before the earlier endpoint. Write $P_j$ for mismatch probability and $M_j$ for expected distance divided by $\sqrt{u_j}$. Initially $P_0+M_0\le C$ by \eqref{eq:heat}. Keep equal walks together at these times. From distinct sites maximally couple the transition laws over the next $3u_j$. At distance at most $B\sqrt{u_j}$ a common ball of radius $\sqrt{u_j}$ has overlap mass at least $p=p(B)>0$ by \eqref{eq:nearheat}, so the probability of coalescence is at least $p$. Markov's inequality and the first-moment heat bound give
\[
 P_{j+1}\le(1-p)P_j+pM_j/B,\qquad
 M_{j+1}\le M_j/2+C P_j.
\]
With $C\ge1$, $B\ge8C$, the quantity $P_j+pM_j/(2C)$ contracts by a fixed factor, since the two coefficients relative to its terms are $1-p/2$ and at most $1/2+2C/B$. Between the indicated times the row $\ell^1$ difference cannot increase. Thus at lag $u\ge D^2$ before the earlier point that difference is $O((D/\sqrt u)^\beta)$ for some $\beta>0$.

In a box we must allow for killing. Compare the walks only to lag $u=D\sqrt\tau$ before the earlier point, with $C_0$ large. Both walks then have run at most $2u$ and at least $\tau/2$ of common time remains. The probability of exiting before comparison is at most $Ce^{-c\sqrt T/\sqrt u}$ for each walk. Indeed sum the heat bound beyond half the margin at lag at most $2u$, and use the restart argument after first exit. When the resulting exponential bound is not small enlarge its prefactor and use probability one. Let $a=t'-u$ be the comparison time and $q=D/\sqrt\tau$. Since $\tau\le T$ and $u=q\tau$, the exit error is at most $C e^{-c/\sqrt q}$. Each killed row is dominated by its extension, so its $\ell^1$ distance to that extension is precisely its missing mass. The triangle inequality and the full-space coupling give
\[
 \|P_{t,a}(x,\cdot)-P_{t',a}(x',\cdot)\|_1
 \le C\bigl(q^{\beta/2}+e^{-c/\sqrt q}\bigr),
\]
where $D/\sqrt u=\sqrt q$. Propagate this signed difference by the common killed kernel $P_{a,s}$, whose supremum is $O(\tau^{-1})$ since $a-s\ge\tau/2$. Taking the geometric mean with the separate exponential upper bounds from \eqref{eq:heat} yields \eqref{eq:old} after decreasing the exponent. The same propagation works without killing in full space. This proof also applies to adjacent sites used below, losing at most one lattice step in the margin.

Squaring \eqref{eq:old}, summing in space and integrating costs at most
$C\int_{C_0D^2}^\infty (D/\sqrt\tau)^{2\alpha}\dd\tau/\tau=O(1)$.
This proves the stated increment estimate. In particular neighboring differences at all ages through $T$ next to an observed site have $L^p$ norm $O(\sqrt p)$ for $p\ge2$ by centering and concentration.

\subsection{Upper width}

Distinct points of $S_g$ have $\rho\ge1$, so signed increments have sub-Gaussian scale at most $C d_*$. Choose one representative per part of a refining sequence in \eqref{eq:gamma}, terminating at singletons. Telescope along the representatives. At step $l\ge1$ divide each child-parent difference in absolute value by $2^{l/2}$ times the parent's diameter, omitting zero denominators. The probability that any ratio exceeds $u$ is at most
$\sum_{l\ge1}2^{2^l+1}\exp(-c u^2 2^l)$, integrable above a fixed large $u$. Hence the expected oscillation from the initial representative is bounded by $C\gamma_2$. That initial height costs $O(\sqrt J)$.

Each omitted point lies at the same site within one time unit of a retained point by maximality. On such a window the $L^p$ norm of the supremum difference from the retained value is $O(\sqrt p)$ by integrating the absolute drift, bounded by neighbor differences times $\Lambda$, and adding the Brownian supremum. Restrict windows to $[0,T]$. There are at most $C R^4$ retained points by unit separation. Taking $p=2+\log(C R^4)$ and bounding the maximum by the $\ell^p$ norm adds at most $C\sqrt J$ in expectation.

\subsection{A growth inequality by exchange}

For nonempty $A\subseteq S_g$ set $F(A)=\E\max_{z\in A} Z_z$. It is increasing and nonnegative. Suppose centers $z_1,\ldots,z_m\in S_g$, $m\ge2$, are pairwise $d_*$-separated by at least $b>0$ and each nonempty $A_j\subseteq S_g$ lies in the $d_*$-ball of radius $b/c_*$ about $z_j$, for a sufficiently large fixed $c_*$. Then
\begin{equation}\label{eq:exchange}
 F\left(\bigcup_j A_j\right)\ge \min_j F(A_j)+c b\sqrt{\log m}.
\end{equation}

For large $b$ write $D=e^{b^2}-1$. The centers are separated by at least $D$ in $\rho$, $D\le R$, and each cluster has radius at most $D^{1/8}$ about its center in $\rho$. For each $j$ put input of amplitude $r^{-2}$ on the lag bands $[\eta r^2/2,\eta r^2]$ before the center and spatial balls of radius $r$ there, for dyadic $D^{1/4}\le r\le D^{1/2}$. Normalize each sum to a unit vector $f_j$ in white noise. The sums have disjoint supports across centers by the triangle inequality, and their norms before normalization are comparable to $b$ since there are order $b^2$ bands. All bands lie in available time and space. For points in $A_j$, temporal offsets are at most $D^{1/4}$ and spatial offsets at most $D^{1/8}$. Thus for large $D$ each band precedes every such point with lag at most $2\eta r^2$, and a spatial ball of radius $r/2$ there fits the input ball. Choose $\eta$ small enough for this row mass estimate. Each band delivers a constant before normalization. The own response is at least $cb$. A foreign input has response at most
$CD^{-2}\|f_i\|_1\le C/(bD)$ by distance and the sum of $O(r^2)$ masses before normalization.

For $b$ below the fixed large cutoff enlarge $c_*$ so $b/c_*<\sqrt{\log 2}$. Unit separation then forces $A_j=\{z_j\}$. Take $f_j$ to be the normalized indicator at the tested site over the last $\eta'$ time units. These supports are disjoint by unit separation. The own transition probability is at least $e^{-4\Lambda\eta'}$. The foreign probability on the support, taken as zero for unavailable times, is uniformly less than one. For lags below $1/2$ a competing site must differ and the no-jump event excludes it. For lags at least $1/2$, on the last half-unit of the extended walk, staying and making exactly one specified jump each have uniformly positive probability and give different sites. Killing only decreases the probabilities. Choose $\eta'$ small. In both regimes the response at every point of $A_j$ to $f_j-f_i$, $i\ne j$, is at least $c b$ for every common frozen operator.

Let $G_j=W(f_j)$, independent standard normals. Swap $G_j$ with the largest coordinate, leaving the orthogonal remainder alone. With $J_*$ the index of the largest coordinate, the noise after the swap for fixed $j$ has the law conditional on $J_*=j$. Given the order statistics every permutation with the largest rank at $j$ has exactly $m$ preimages under the swap. The increase in the maximum on $A_j$ is at least $cb(\max_i G_i-G_j)$ by the signed response estimate on the two realized paths. In particular
\[
 \E\left[\max_{z\in\cup_i A_i} Z_z\,\middle|\,J_*=j\right]
 \ge F(A_j)+c b\,\E[\max_i G_i-G_j].
\]
Average over the uniform winning index. Since $\E G_j=0$ and $\E\max_i G_i\gtrsim\sqrt{\log m}$ by the independent normal tail, this proves \eqref{eq:exchange}. The heights themselves need no independence.

\subsection{From growth to refining partitions}

We detail this chaining step, related to the growth criterion in van Handel \cite[Definitions 6.6--6.8 and Theorem 6.9]{chain}. Write $S=S_g$, $D_*=\diam_{d_*}S$, omitting the trivial singleton case. Set $a_j=D_* H^{-j}$ with fixed $H>2c_*$. Start with $\mathcal A_0=\{S\}$. In each parent of $\mathcal A_{j-1}$, repeatedly choose a center in the remaining set maximizing $F$ on its intersection with the closed ball of radius $a_j/c_*$. Record that small intersection, then remove the whole remaining ball of radius $a_j$ as a child of $\mathcal A_j$. Number children in order. Repeat down to singletons.

For a given point let $i_j$ be its child number. The first $i_j$ centers are separated by $a_j$ and the recorded values of $F$ are nonincreasing. The next generation part $\mathcal A_{j+1}(z)$ has diameter at most $2a_{j+1}\le a_j/c_*$ and was still available when child $i_j$ was chosen. A center in this next part could have captured it in a small ball. Therefore \eqref{eq:exchange} gives
\[
 c a_j\sqrt{\log i_j}
   \le F(\mathcal A_{j-1}(z))-F(\mathcal A_{j+1}(z)).
\]
For $i_j=1$ use monotonicity. Extend terminal parts by singletons. Summing costs at most $2F(S)$ on every path.

Encode each positive integer $i$ by $\lfloor\log_2 i\rfloor$ zeroes followed by its binary expansion, a prefix-free code of length $l(i)=1+2\lfloor\log_2 i\rfloor$. Concatenate along paths and pad terminal paths with zeros. At level $n\ge1$ partition by the first $2^n$ bits, taking level zero trivial. These partitions meet the required budgets. If $B_j=\sum_{h\le j}l(i_h)$ and $B_{j-1}\le2^n<B_j$, the completed labels fix the parent, of diameter at most $2a_{j-1}$. A completed terminal path fixes a singleton. Summing the geometric weights over each such range bounds the path sum by
\[
 D_*+C\sum_j a_{j-1}\sqrt{B_j}
 \le C_H\left(D_*+\sum_j a_j\sqrt{\log i_j}\right).
\]
For the last step use $\sqrt{B_j}\le\sum_{h\le j}\sqrt{l(i_h)}$ and sum the geometric tail. Thus $\gamma_2(S,d_*)\lesssim D_*+F(S)$. Since $D_*\lesssim\sqrt J$ and $F(S)\le\E Y_g$ by symmetry, \eqref{eq:baseline} finishes \eqref{eq:width}.

\section{Simultaneous tests and conditional tails}\label{sec:tails}

\subsection{A sufficient lift}

In either setting $\E Y_g\asymp b_g$ and $Y_g$ has squared input Lipschitz constant at most $C J_g$. Take a feasible $u$ in \eqref{eq:V}, $h=\evalmap u$. For $B$ a sufficiently large fixed constant, concentration gives
\[
 P(Y_g>B h_g)\le\tfrac12 e^{-h_g^2/J_g}.
\]
The slack events $Y_g\le B h_g$ are increasing, so association and $\log(1-x)\ge-2x$ for $0\le x\le1/2$ give intersection probability at least $\exp(-f(h))$. Use \eqref{eq:dual} and \eqref{eq:lift} to raise all observations by at least $2Bh_g$ in their pieces at squared cost at most $C\|u\|^2$. The slack intersection now gives strict positivity everywhere with uniform margin at least $B$. Equation \eqref{eq:shift} gives
\begin{equation}\label{eq:uppercost}
 D(E)\le C_* V .
\end{equation}
Crucially $C_*$ is independent of the refinement parameter $\delta$.

\subsection{What any successful law must pay}

Take any driver law $\nu$ supported on $A_E$ with finite $D_\nu=\KL(\nu\Vert P)$, and let $\mu_g=\E_\nu Z_{z_g}\ge0$. Applying \eqref{eq:entropy} first to the weighted deficits, which vanish under $\nu$, then to the centered heights, gives for every $p\ge0$
\begin{equation}\label{eq:global}
 p\cdot b+p\cdot\mu\le C\sqrt{D_\nu Q(p)} .
\end{equation}
The remaining assertion is
\begin{equation}\label{eq:residual}
 \sum_g e^{-C_\delta\mu_g^2/J_g}\le C'_\delta D_\nu ,
\end{equation}
with no $\delta$ dependence needed above dimension two. It is important here to pay for simultaneous tests together.

For a planar leaf time bin $[a,a+R^2)$ assign the slab
$I=[a-R^2/2,a+R^2]$ to all its spatial representatives in the same band. Every representative has at least $R^2/2$ fresh past in this slab. Slabs in a band lie in $[L^2/2,4L^2]$. Parities of $k$ and $a/R^2$ split the collection into at most four families disjoint within each family up to endpoints. For $d>2$ assign $I=[k-1,k+1]$ to the entire bin $[k,k+1)$, using two parities. Start sufficiently early and extend the drivers past the last test if necessary. Let $D_I$ be the relative entropy of the conditional law of the increments on $I$ under $\nu$ against the free increments, given the entire past at the slab start. This is a random variable of the past. The entropy chain rule along each family gives
\begin{equation}\label{eq:chain}
 \sum_I \E_\nu D_I\le4D_\nu.
\end{equation}
To see this for one family, split the driver path chronologically into gaps and the listed intervals, including an initial gap if necessary. The free law of the increments on these pieces is a product. Each expected conditional relative entropy in the chain rule conditions on \emph{all} preceding pieces, including gaps. The sum over the slabs alone can only decrease when we drop the nonnegative costs of the gaps. If we have extended the time horizon, give the extra increments their free independent law under both measures.

Fix a past for one slab $I$ and write $P_I,\E_I$ for the free law and expectation of its increments at this past. For representatives assigned to this slab put
\[
 m_g=\E_I Z_{z_g},\qquad
 a_g=\frac{\E_I[(-Z_{z_g})_+]}{s_g},\qquad
 l_g=\E_\nu[Z_{z_g}\mid\text{past at start of } I].
\]
Conditional on this past, any linear combination with coefficients $w_g$ of the normalized heights $Z_{z_g}/s_g$ or of their negative parts has fresh squared Lipschitz constant at most $C\sum_g w_g^2$. Indeed in the plane restrict the envelope products to $I$. The larger width is $O(R)$, and the spatial convolution bound followed by integration gives
\[
 \int_I\sum_y H_{z_g}(y,s)H_{z_{g'}}(y,s)\dd s
 \le C J_g e^{-c|x_g-x_{g'}|_\infty/R}.
\]
Keep half the spatial exponential for the displayed decay and integrate $O((1+\text{lag})^{-1})$ through $O(R^2)$ for the logarithm. There is only one representative per spatial $R$-box. Thus after normalization the row sums are bounded even at seams. In the stationary case the lag is bounded by two and the exponential in space has bounded row sums with one representative per site. Absolute coefficients therefore suffice for the stated estimate.

All the assigned heights are functions of the fixed past and the increments on $I$. For $\nu$-almost every past their negative parts vanish under the conditional law of those increments. In particular $l_g\ge0$. Write $a=(a_g)_{g\text{ assigned to } I}$. Apply \eqref{eq:entropy} at this past to the sum of normalized negative parts with weights $a_g$. Its free mean is $\|a\|_2^2$, its changed mean is zero, and its input Lipschitz constant is at most $C\|a\|_2$. For signed height tests the analogous bound reads
\[
 \left|\sum_{g\text{ assigned to } I} w_g(l_g-m_g)/s_g\right|
       \le C\|w\|_2\sqrt{D_I}.
\]
Dividing in the first test when $a\ne0$ and taking the Euclidean dual norm in the second give
\begin{equation}\label{eq:both}
 \sum_{g\text{ assigned to } I} a_g^2\le C D_I,\qquad
 \sum_{g\text{ assigned to } I}\frac{(l_g-m_g)^2}{J_g}\le C D_I .
\end{equation}
No conditional independence of the representatives is assumed.

The free conditional variance is at most $C J_g$, so the value is at most $m_g+C_1 s_g$ with probability at least half. From that same past, use \eqref{eq:pulse} or the terminal site pulse to depress this one endpoint by $(m_g)_++(C_1+1)s_g$. Call this input $f_g$. Its amplitude depends on the past through $m_g$ and is fixed before sampling the free increments. It is supported in $I$ and
$\|f_g\|_2^2\le C_\delta(1+(m_g)_+^2/J_g)$.
On the half-probability event the translated value is at most $-s_g$. Thus the translated slab law assigns at least $1/2$ to that lower tail. By \eqref{eq:shift},
\begin{equation}\label{eq:lowerpulse}
 a_g\ge P_I(Z_{z_g}\le-s_g)
      \ge \tfrac14\exp\{-C_\delta[(m_g)_+^2/J_g+1]\}.
\end{equation}
Each endpoint uses its own shift for this free probability estimate. The sum in \eqref{eq:both} is taken under a single conditional law. No simultaneous downward shifts are required.

If $m_g\le l_g+s_g$, then $(m_g)_+^2/J_g\le2l_g^2/J_g+2$. Squaring \eqref{eq:lowerpulse} bounds $e^{-C_\delta l_g^2/J_g}$ by $C'_\delta a_g^2$ after increasing the constants. In the other case $(l_g-m_g)^2/J_g>1$. Thus at fixed past,
\[
 \sum_{g\text{ assigned to }I} e^{-C_\delta l_g^2/J_g}
 \le C'_\delta \sum_{g\text{ assigned to }I}
              \left(a_g^2+\frac{(l_g-m_g)^2}{J_g}\right)
 \le C''_\delta D_I .
\]
Take expectations under $\nu$ and sum using \eqref{eq:chain}. For each individual $g$, $\nu(l_g\le2\mu_g)\ge1/2$ by Markov, including the zero case by nonnegativity. Hence $\E_\nu e^{-C_\delta l_g^2/J_g}\ge\tfrac12 e^{-4C_\delta\mu_g^2/J_g}$. This proves \eqref{eq:residual} without imposing a simultaneous typical-past condition.

Apply \eqref{eq:dual} and \eqref{eq:global} to $b+B_\delta\mu$. The resulting $u$ has squared cost $O_\delta(D_\nu)$ and evaluations at least this vector. With $B_\delta$ sufficiently large, \eqref{eq:residual} gives $f(\evalmap u)\lesssim_\delta D_\nu$. Taking $\nu=P(\cdot\mid A_E)$, which exists by \eqref{eq:uppercost}, yields $V\lesssim_\delta D(E)$. This proves both variational comparisons for the indicated starts.

\subsection{Passage to the stationary record}

For the stationary case the estimates so far are uniform for sufficiently remote finite starts. The record minimum has no atom at zero in the limiting field. Indeed condition on the past up to one unit before the earliest test and decompose the remaining white noise into a scalar standard normal coordinate along the normalized indicator of all tested sites over the interval from one unit before the first test through the last, and an independent remainder. For every positive increase in that coordinate the no-jump contribution over each last half unit raises every tested height by at least a fixed positive multiple of the increase, depending on $E$. The minimum is thus strictly increasing in this coordinate. The scalar normal has no atoms. The same argument applies to each representative alone.

By Section~\ref{sec:limit}, convergence is uniform in probability on these finitely many sites over the time window. Thus strict success probabilities converge. The compact planar proof already works on whole pieces with uniform slack, including when the infimum over a half-open piece is not attained. This proves \eqref{eq:stat} and \eqref{eq:plane}. The line consequence is derived in Section~\ref{sec:examples}.

\section{Detecting conditioning with an ideal linear statistic}\label{sec:detector}

For a regular Gaussian comparison, Feldheim, Feldheim and Muirhead \cite[Theorem 2 and Corollary 1.2]{FFM} study a macroscopic average under positivity. In Corollary~\ref{thm:detect} we need weights adapted to the geometry of the prescribed record. In the plane take a finer grid with $0<\delta\le1/4$ to be fixed. Use \eqref{eq:V} and let $u^*$ be its minimizer, $h^*=\evalmap u^*$. There are weights $p_g\ge0$ with
\begin{equation}\label{eq:kkt}
 u^*=\sum_g p_g\psi_g,\qquad Q(p)\le V,\qquad
 2p\cdot h\ge V-f(h)\quad(h\ge b).
\end{equation}
Indeed nonnegative multipliers $\xi$ for the active linear constraints give $2p=\xi-\nabla f(h^*)$ by stationarity, with $\xi_g=0$ off the active constraints. To see the multiplier assertion, the objective gradient has nonnegative inner product with every direction of nonnegative evaluation on the active constraints, since small positive steps in those directions are feasible. Separation from the finitely generated cone of active normals therefore puts it in that cone. Since $\nabla f\le0$, $p\ge0$. We have $p\cdot h^*=Q(p)=\|u^*\|^2$. The tangent inequality for $f$ at $h^*$ and $\xi\cdot(h-h^*)\ge0$ give
$2p\cdot h\ge2Q(p)+f(h^*)-f(h)$, proving \eqref{eq:kkt}.

Define
\[
 S=\sum_g p_g Z_{z_g},\qquad B=p\cdot s .
\]
Choose a constant $C_0>C_*$ from \eqref{eq:uppercost} before choosing $\delta$. We show that for some fixed $a>0$ and \emph{every} successful law of entropy $D_\nu\le C_0 V$,
\begin{equation}\label{eq:sep}
 \E_\nu S+B\ge a V .
\end{equation}
By \eqref{eq:residual} the vector $h=b+M(s+\mu)$ satisfies $f(h)\le V/4$ for a sufficiently large fixed $M$ (possibly depending on $\delta$). Indeed take $M^2$ at least the exponent constant and use the extra factor $e^{-M^2}$ from $s$. In $d>2$, $b=s$, so \eqref{eq:kkt} proves \eqref{eq:sep} immediately. For the plane we must account for the width of a leaf even though we read only one height there.

\subsection{The cost of an oscillation}

Let $U_g=Z_{z_g}-\inf_{z\in E_g} Z_z$. For all sufficiently late bands $k\ge k_0(\delta)$ the sum $\sum_{g\ {\rm late}}p_g U_g$ has squared input Lipschitz constant bounded by
\begin{equation}\label{eq:small}
 C\delta Q(p)
\end{equation}
with $C$ independent of $\delta$. To verify this take one comparison point per leaf, allowing near maximizers of the absolute difference in response. Use the same secant evolution for the representative and this point. Split the response at lag $R^4$ from the later endpoint of each pair. On older noise $D\le1+R$ in \eqref{eq:old}, so the absolute difference is bounded by $CR^{-\alpha}$ times an envelope at the later endpoint, with adjusted constants. Choose $k_0$ so $R^{-2\alpha}\le\delta$ and $R^4\ge C_0'(1+R)^2$ for the lag requirement. Apply \eqref{eq:joint}.

On recent noise both rows can be bounded separately by envelopes restricted to their own lags at most $R^4$. These time supports over different bands overlap boundedly since $R^4\le L$ and the bands are late. Within one band repeat the product calculation with top radius $R^2$. Only boundedly many neighboring top time bins overlap, the spatial tail is summable on top boxes, and the logarithm through radius $R^2$ is dominated by a constant times the scale count from $R$ to $R^2$, with the constant term covered by top boxes. In detail, when the separation is below $R$ there are $1+\log_2 R$ retained levels, enough for the full $\log(R^2)$ up to factors. At larger separations count containing radii and use the neighboring-box estimate as before. The squared cost per band is therefore at most
\[
 C\sum_{r=R,2R,\ldots,R^2}\ \sum_{v:\,{\rm side}(v)=r}p(v)^2
\]
with nodes restricted to that band. The inner sums are nondecreasing with $r$ by positivity. The retained bottom levels number $\lfloor\delta k\rfloor+1$ out of $k-\lfloor\delta k\rfloor+1$, a fraction at most $C\delta$ for $k_0\ge1/\delta$. This proves \eqref{eq:small}.

By \eqref{eq:width} and $Y_g\le U_g+(-Z_{z_g})_+$ we have $b_g\le C(\E U_g+s_g)$ with a uniform $C$. In the finitely many early bands $b_g\le C_\delta s_g$ by bounded cardinality of the separated sets. On success $U_g\le Z_{z_g}$. Applying \eqref{eq:entropy} to the late sum and using \eqref{eq:small} yields
\[
 p\cdot b\le C p\cdot\mu+C_\delta B+C\sqrt{C_0\delta}\,V .
\]
Choose $\delta$ small enough that the last term is at most $V/8$, then choose $M$ as above. Now \eqref{eq:kkt} gives
\[
 3V/8\le p\cdot h
       =p\cdot b+M(B+p\cdot\mu)
       \le V/8+C'_\delta(B+\E_\nu S).
\]
This proves \eqref{eq:sep}. The threshold and weights are chosen before observing the field, and the same separation holds for every law under the entropy ceiling.

\subsection{A threshold from the two terms in the separation}

If $B<aV/2$, conditioning on $A_E\cap\{S\le aV/4\}$ would violate \eqref{eq:sep} if the event had probability at least $e^{-C_0 V}$. Thus its conditional probability given $A_E$ is at most $e^{-(C_0-C_*)V}$. If $B\ge aV/2$, use $M_+=\sum_g p_g(Z_{z_g})_+$. On $A_E$ it equals $S$, and association gives
\[
 P(S\le x\mid A_E)=P(M_+\le x\mid A_E)\le P(M_+\le x).
\]
Now $\E M_+\gtrsim B$ by \eqref{eq:baseline}, and the squared input Lipschitz constant is $O(V)$ by \eqref{eq:joint}. Concentration therefore gives the same exponential order of upper bound for small enough $x=c_1 V$. Taking the smaller threshold in both cases and using the centered free tail of $S$ gives
\[
 P(S\ge c_1 V)\le e^{-c_2 V},\qquad
 P(S\le c_1 V\mid A_E)\le e^{-c_2 V}.
\]
These bounds in the stationary case pass from remote finite starts with the same geometric weights. The threshold has no atom since $p\ne0$ and the common positive noise direction of Section~\ref{sec:tails} strictly increases $S$.

For the bit $\ind_{\{S\ge c_1 V\}}$ with free and conditional acceptance probabilities $p_0,p_1$, binary relative entropy is at least $p_1\log(1/p_0)-\log2$. This is $\gtrsim V$ for large $V$. For bounded $V$ take the sign of one representative, certain on success and of free probability at most $1/2$ by symmetry. Data processing always bounds this entropy above by $D(E)$. This finishes the proof of Corollary~\ref{thm:detect}.

\section{Consequences and tests of the geometry}\label{sec:examples}

\subsection{One leaf, many leaves and a continuous line}

A record within one planar leaf costs
\begin{equation}\label{eq:oneleaf}
 D(E)\asymp 1+\gamma_2(S_g,d_*)^2/J_g .
\end{equation}
Indeed a prescribed height $h$ costs $h^2$ divided by the number of ancestors, by equal distribution, and there are order $J_g$ ancestors. Take $h=b_g$ for the upper bound, paying at most one residual penalty. For example $\lfloor J\rfloor$ consecutive integer tests at one site fitting in a late leaf cost order one. The diameter is $O(\sqrt{\log(2+J)})$ and keeping one part until the budget permits singletons gives width $O(\log(2+J))$.

To see the separate role of the residual penalty, keep $N$ singleton tests in distinct leaves of one root and suppose the uniform mass has forest energy at most $C_1(1+J/N)$. Allow constants here to depend on $C_1$. Then
\begin{equation}\label{eq:many}
 D(E)\asymp J\log(1+N/J).
\end{equation}
For mean lift $H$ the squared cost is at least $cH^2/(1+J/N)$ by \eqref{eq:dual}. Jensen on $h\ge\sqrt J$ bounds the penalty below by $N e^{-H^2/J}$. If $N\le J$ the floor alone gives order $N$. Otherwise put $y=N/J\ge1$. Either $H^2/J\ge\tfrac12\log(1+y)$ or the penalty is at least $Jy/\sqrt{1+y}$, both sufficient. For the upper bound when $N\le J$, take the nodewise maximum of the $N$ separate path solutions of height $\sqrt J$, paying $O(N)$ in squared cost and at most $N$ in penalty. When $N>J$ a single root lift of squared height $C J\log(1+N/J)$ suffices.

Take a full one-site band $[L^2,4L^2)$ with the original $R=2^{\lfloor k/2\rfloor}$. In one root time bin keep one point per leaf, so $N=L^2/R^2\asymp L$. At scale $r$ each of $L^2/r^2$ nodes has mass $r^2/L^2$. Thus the uniform energy is $\sum_r r^2/L^2=O(1)$. Equation \eqref{eq:many} gives a lower cost of order $J^2$ for large $L$. For an entire band, $|S_g|\le C R^4$ and $\diam_{d_*} S_g\le C\sqrt J$, so the singleton partition bound gives $b_g\le C J$. Lifting each of the three roots by a sufficiently large multiple of $J$ costs $O(J^2)$ and dominates the penalty over $O(L)$ leaves. The same upper bound holds for incomplete bands. The program separates over roots, so summing complete bands for the lower bound and all intersected bands for the upper bound proves the continuous line assertion of Theorem~\ref{thm:plane}. For small horizons use the single-test lower bound.

In the access experiment on the same line at ages $[\sqrt T,T]$ for large $T$, there are order $\log T$ complete access cells. Each has minimum energy between one and a constant. For the upper bound take a regular grid of order $L^2$ times in an interval of length comparable to $L^2$ there. Off-diagonal logarithms at index gap $j$ are bounded by $C+\log(L^2/j)$, of bounded average by integral comparison, and the diagonal contributes $O(J/L^2)$. Allocating mass equally across complete cells gives $I\lesssim1/\log T$, while the sum of squared cell masses gives the reverse. Thus at fixed noise and $n=\lceil(\log T)^3\rceil$ the level risk is of order $1/\log T$.

\subsection{Two clocks with the same dyadic counts}

Even specifying every aligned dyadic occupancy count leaves room for different persistence orders. For comparison with distinctions between entropy numbers and Gaussian small deviations see Weber \cite[Theorem 2.1]{Weber}. Here we keep the field fixed. Take $m\ge1$ and set
\[
 k=16\cdot4^{2m},\qquad L=2^k,\qquad t_0=L^2,\qquad
 q_j=k/4^j,\quad \ell_j=4^j\quad(1\le j\le m).
\]
Use integer times at one site inside $[t_0,t_0+4^{q_1})$, contained in one leaf. Subdivide time intervals into four equal children. A split keeps the two extreme children, and a nonsplit keeps just one. Between the specified stages keep one child per occupied interval. Preserve the first and last integer endpoints by always retaining their children.

Initially $N_0=1$. Stage $j$ starts with $N_{j-1}$ intervals of length $4^{q_j}$. At substep $a=0,\ldots,\ell_j-1$ split exactly $2^a$ current intervals, giving all others one child. This is feasible since the current count is $N_{j-1}+2^a-1$. It gives
\[
 N_j=N_{j-1}+2^{\ell_j}-1 .
\]
There is room before the next stage since $q_j\ge16\ell_j$. Continue to unit intervals. The first split preserves both extremes and subsequent choices can preserve them separately. The two clocks below therefore have the same number of tests and the same endpoints. Counts agree at every aligned power of four, and also at intermediate halvings because the extreme children occupy opposite halves. The initial interval is aligned at every finer scale and all coarser counts agree.

\paragraph{Concentrated splits.}
At each stage expand fully just the leftmost starting interval. Except for the continuing first point, final points created at stage $j$ are within $4^{q_j}$ time units of $t_0$. Their differences from the first reading have squared input Lipschitz constants $O(q_j)$ by Section~\ref{sec:width}. The union bound for a difference larger in absolute value than $u\sqrt k$ is bounded by
\[
 \sum_{j=1}^m 2^{\ell_j+1}e^{-c u^2 4^j},
\]
integrable for large $u$ uniformly in $m$. Including the first value, $\E Y_g=O(\sqrt k)$. The cost is of order one by \eqref{eq:width} and \eqref{eq:oneleaf}.

\paragraph{Distributed splits.}
Ensure each starting interval has at least $2^{\ell_j/2}$ descendants by the end of stage $j$. Indeed $a_0=\lceil\log_2 N_{j-1}\rceil\le\ell_j/2$ by the count formula. Split arbitrarily up to depth $a_0$ and mark one descendant of each starting interval. At every remaining substep split all marked intervals and mark both their children, filling the remaining quota arbitrarily. The marked count never exceeds $2^a$. Distinct end-of-stage intervals are separated by at least $4^{q_j-\ell_j}$ in time by the extreme-child rule at their first divergence. Their final observations therefore have $d_*$-distance at least $c\sqrt{q_j}$.

Divide probability equally among the end-of-stage descendants of each starting interval at each stage. Each such descendant has mass at most $2^{-\ell_j/2}$. At level $2j-2$ of any admissible partition, there are at most $2^{\ell_j/4}$ parts. Those of diameter below $c\sqrt{q_j}$ cover at most $2^{-\ell_j/4}$ mass since each lies in one descendant. Averaging the path sum in \eqref{eq:gamma}, stage $j$ thus forces a contribution at least $c'2^{j-1}\sqrt{q_j}\asymp\sqrt k$. Hence $\gamma_2\gtrsim m\sqrt k$. Conversely telescope between representatives of successive stages, choosing final observations as representatives. At stage $j$ there are at most $N_j\le2^{\ell_j+1}$ links, each with squared increment scale $O(q_j)$. The expected largest absolute link is $O(\sqrt{q_j\ell_j})=O(\sqrt k)$ by the sub-Gaussian union bound. Summing and including the initial value gives $\E Y_g\lesssim m\sqrt k$. The persistence cost is therefore of order $m^2$.

For either clock and $C^2$ bonds, all readings for large $k$ lie in a single access cell of side $L/4$ and have pairwise $\rho$-distance at most $2^{q_1}$. Hence every access kernel entry there is comparable to $k$. The exact translation information per squared shift is of order $1/k$ for both clocks by Theorem~\ref{thm:kl}.

\subsection{Stationary rows and an irregular union}

Let $M\ge1$ be the largest row sum of $K$ for $N$ stationary representatives. Suppose every row sum is at least $c_0 M$ with fixed $c_0>0$, allowing comparison constants here to depend on $c_0$. Then
\begin{equation}\label{eq:row}
 D(E)\asymp (N/M)\log(1+M).
\end{equation}
Use uniform charges $C\sqrt{\log(1+M)}/M$ for the upper bound. For the lower bound, $G$ has operator norm at most $CM$ by row sums. Hence for $a\ge0$,
\[
 \|Ka\|_2^2\le C\|Ga\|_2^2\le CM a^\top G a\le C'M a^\top K a .
\]
Jensen with $x=\|Ka\|_2^2/N$ reduces the lower bound to minimizing $N(cx/M+e^{-x})$ on $x\ge0$. For bounded $M\ge1$ this is comparable to $N$, and for large $M$ the minimizer is $\log(M/c)$. At one site for $N$ consecutive integer times the row sums are comparable to $\sum_{j=1}^N j^{(2-d)/2}$. The costs as $N$ grows are respectively $\sqrt N\log N$, $N\log\log N/\log N$ and $N$ in dimensions three, four and above four.

A static lattice cube of side $r$ has row sums of order $r^2$ by shell counting, hence cost of order $r^{d-2}\log r$. Add $m=\lceil r^{d-2}\sqrt{\log r}\rceil$ sites at the same time, separated from one another and the cube far enough that each added row has bounded sum. Restriction to the cube and association with the additional signs show that the cost remains of order $r^{d-2}\log r$. Here individual signs have probability $1/2$ by symmetry and atomlessness. Yet the reciprocal level energy is of order $m$. Uniform mass on the added sites gives energy $O(1/m)$, and mass $a$ on the cube costs at least $cr^{2-d}a^2$ there and $(1-a)^2/m$ on the other diagonal entries. Thus the added sites alone suffice for the order of level information.

In the unit harmonic case those same added sites can retain only $O(m)$ relative entropy for detection. At fixed $r,m$ send the separations to infinity. The Gaussian covariance at one time is the Green kernel $\int_0^\infty e^{s\Delta}\dd s$ by integrating the two response rows. Its off-diagonal decay follows from \eqref{eq:heat}, so the law tends to the product of the cube law and independent added normals. All finite limiting covariance matrices are nonsingular by the contribution of a short recent interval. The likelihood ratio on the added vector equals its sign-event indicator times the conditional cube success probability divided by the joint success probability. Gaussian conditioning gives pointwise convergence off the coordinate planes and a uniform bound at fixed $r,m$. The free densities have a common integrable Gaussian majorant for sufficiently large separations. Dominated convergence for the ratio times its logarithm gives limiting entropy $m\log2$. Choose finite separations for each $r$ so the entropy is at most $2m\log2=o(D(E))$.

\subsection{Why interior clearance matters}

In dimension two take unit harmonic bonds, zero start and observations one lattice step from a straight clamped edge of a rectangle. The killed return kernel is bounded above by the half-plane kernel. Reflection in the edge gives the latter as $p_u(0)-p_u(2e_1)$ for the unrestricted walk. Fourier inversion with symbol $2\sum_{j=1}^2(1-\cos\xi_j)$ bounds this difference by
\[
 C\int_{[-\pi,\pi]^2}|\xi|^2 e^{-cu|\xi|^2}\dd\xi
 \le C'(1+u)^{-2}.
\]
Write $p_u^{\rm box}$ for the killed kernel. By symmetry and the semigroup property the flat-start covariance at a fixed site $x$ is
\[
 \operatorname{Cov}(Z_x(t),Z_x(t'))
 = 2\int_0^{t\wedge t'}p_{t+t'-2a}^{\rm box}(x,x)\dd a
 = \int_{|t-t'|}^{t+t'}p_u^{\rm box}(x,x)\dd u .
\] It is at most $C/(1+|t-t'|)$, and variances from age one are bounded below by the no-jump term. Thus at integer times $1,\ldots,N$ the sum of negative parts has expectation at least $cN$ and squared Gaussian Lipschitz constant at most $CN\log(2+N)$, by nonnegative covariance and the row sums. Positivity costs at least $cN/\log(2+N)$, precluding a uniform cubed-log bound without clearance. For level estimation translate the start and the clamp together by $\theta$. With one conversion per integer time in $[N/2,N]$ and fixed $s$, calibrated bits with $\sigma=s$ give risk $O(\log(2+N)/N)$ there. The marginal variance bound controls the slope and the Gram matrix of harmonic response rows equals the covariance, whose row sums control the conditional bit means as in Section~\ref{sec:schedule}. An interior site over these ages occupies only boundedly many access cells and has a constant risk floor.

There is also a static obstruction above two dimensions. Take a side-$r$ patch of $N=r^{d-1}$ sites in one layer next to a flat clamp in unit harmonic equilibrium. The Dirichlet energy dominates the squared norm on the patch by the edges to the clamp. For a vector $v$ supported on the patch the inverse Dirichlet Laplacian therefore satisfies
\[
 v^\top(-\Delta_{\rm box})^{-1}v
 =\sup_f\{2v\cdot f-\|\nabla f\|_2^2\}\le\|v\|_2^2.
\]
This is the covariance form. Marginal variances are bounded below by testing at a single site with a scalar multiple of its indicator. The sum of negative parts has mean at least $cN$ and squared Gaussian Lipschitz constant at most $N$, so the cost is at least $c'N$. In infinite space the patch row sums are comparable to $r$ by shell counting in dimension $d-1$. Equation \eqref{eq:row} gives only order $r^{d-2}\log r$. These examples leave the minimal clearance undetermined.

\appendix
\section{Heat bounds for the frozen rates}\label{sec:heatproof}

We prove \eqref{eq:heat} and \eqref{eq:nearheat} with constants uniform in the rate path. Work on $\Z^d$ without killing, with counting measure for all norms in this appendix. Write $U(t,s)$ for the evolution of a column of masses, with generator $L_t$. Positivity and conservation in both directions follow from the walk representation and symmetry of each generator. The transpose evolution uses the same rates in reverse time, so the estimates apply equally to rows. All energy differentials below hold almost everywhere in time.

\subsection{An upper bound with spatial decay}

Let $p_v$ be the distribution at elapsed time $v$ from a point $x$. Then
\[
 \frac{\mathrm{d}}{\mathrm{d}v}\|p_v\|_2^2
     =-2\sum_e a_e|\nabla_e p_v|^2,\qquad
 \|p_v\|_2\le C(1+v)^{-d/4}.
\]
For the inequality, splitting the lattice Fourier integral at frequency $b\le1$ gives
$\|p\|_2^2\le C b^d\|p\|_1^2+C b^{-2}\|\nabla p\|_2^2$.
The first term uses the supremum bound for the Fourier transform and the second uses the symbol $2\sum_i(1-\cos\xi_i)\gtrsim|\xi|^2$ on the frequency cube. With $\|p\|_1=1$, choose $b$ a small constant times $\|p\|_2^{2/d}$. The differential inequality for $y=\|p_v\|_2^2$ becomes $y'\le-c y^{1+2/d}$, as required.

For sets $A,B$ at distance at least $h$ and $v>0$,
\begin{equation}\label{eq:off}
 \|\ind_B U(s+v,s)\ind_A\|_{2\to2}
 \le \exp\{-c\min(h^2/v,h)\}.
\end{equation}
Indeed let $m(z)=\exp(\alpha\min\{h,\dist(z,A)\})$, $0\le\alpha\le1$. For a solution $w$, testing against $m^2 w$ uses the edge identity
\[
 \nabla w\,\nabla(m^2 w)=|\nabla(mw)|^2-w_x w_y|\nabla m|^2
\]
on $\{x,y\}$. Neighbor weight ratios are between $e^{-\alpha}$ and $e^\alpha$, so the derivative of $\|mw\|_2^2$ is at most $C\alpha^2\|mw\|_2^2$. The operator norm is at most $\exp(C\alpha^2v-\alpha h)$. Choose $\alpha$ a sufficiently small constant times $\min(h/v,1)$.

We need the decay and the power of time together. Write
$F(v,R)=\|\ind_{\{|\,\cdot-x|_\infty\ge R\}}p_v\|_2$.
For $v\ge1$, $R\ge\sqrt v$, put $v_j=2^{-j}v$ and $R_j=2^{-j/4}R$. Stop at the first $J$ with $v_J\le1$. At $v_{j+1}$ split the mass inside radius $R_{j+1}$ from the rest. Apply \eqref{eq:off} to the inside mass and contraction to the rest. Since $R_j-R_{j+1}\asymp R_j$, for $j<J$ this gives
\[
 F(v_j,R_j)\le F(v_{j+1},R_{j+1})
       + C v_j^{-d/4}\exp\{-c\min(R_j^2/v_j,R_j)\}.
\]
Writing $a=R/\sqrt v\ge1$, both quantities in the minimum are at least $c a 2^{j/4}$ for $j\le J$. The final term $F(v_J,R_J)$ has the same exponential bound by \eqref{eq:off} from the starting point. Summing uses
$\sum_{j\ge0}2^{jd/4}\exp(-c a2^{j/4})\le C e^{-c'a}$.
Together with the unrestricted norm bound for smaller $R$ and \eqref{eq:off} for $v<1$, this yields
\[
 F(v,R)\le C(1+v)^{-d/4} e^{-cR/(1+\sqrt v)} .
\]
Now split the transition at the midpoint. At each intermediate site one of the distances to the endpoints is at least half their separation. Use the tail norm on that side and the unrestricted norm on the other in Cauchy--Schwarz. This proves \eqref{eq:heat}.

\subsection{A lower bound on the full lattice}

Fix a duration $v\ge1$ and endpoints at distance at most $A\sqrt v$. Consider two point distributions, one evolving from the first endpoint and the other from the second with the reversed clock. We show that at the midpoint both have density at least $c_A v^{-d/2}$ on a common set of at least $c_A v^{d/2}$ sites. Their scalar product gives the lower bound in \eqref{eq:nearheat}.

Center a cube of radius $M=\lceil B\sqrt v\rceil$ at the first endpoint, taken as the origin. Choose $B$ large depending on $A$ and the heat constants. Throughout $v/4\le u\le v/2$, either distribution $p_u$ has mass at least $3/4$ in the half cube by the upper bound, and $\|p_u\|_\infty\le C v^{-d/2}$. Use weights
\[
 w_x=\prod_{i=1}^d(1-|x_i|/M)_+^2,\qquad
 W=\sum_x w_x\asymp M^d,\qquad \pi_x=w_x/W.
\]
They satisfy $\sum_e|\nabla_e\sqrt w|^2\le CM^{d-2}$ and
\[
 \operatorname{Var}_\pi f
 \le \frac{C M^2}{W}\sum_{\{x,y\}}\min(w_x,w_y)(f_x-f_y)^2 ,
\]
where the sum is over edges. For the latter inequality in one dimension subtract $f_0$, telescope along the segment from zero and use Cauchy--Schwarz. Each edge is used by at most $M$ sites on its side, all of weight at most the smaller endpoint weight, and the path length is at most $M$. Apply the one-dimensional bound in each coordinate using the variance inequality for products, obtained by conditioning and Jensen.

Set $f_x(u)=\log(v^{d/2}p_u(x))$ and $g(u)=\sum_x\pi_x f_x(u)$. Positivity at positive times follows by prescribing a finite path. Differentiation of the finite sum gives
\[
 Wg'(u)=\sum_{\{x,y\}} a_{xy}
       \left[w_x(b-1)+w_y(b^{-1}-1)\right],
 \qquad b=p_u(y)/p_u(x).
\]
The bracket equals
$(\sqrt{w_x b}-\sqrt{w_y/b})^2-(\sqrt{w_x}-\sqrt{w_y})^2$.
Orient the edge so $b\ge1$. Expand the first difference as
$\sqrt{w_x}(\sqrt b-1/\sqrt b)+(\sqrt{w_x}-\sqrt{w_y})/\sqrt b$.
Since $\sqrt b-1/\sqrt b\ge\log b$, the bracket is at least
$\tfrac12\min(w_x,w_y)(\log b)^2-2(\sqrt{w_x}-\sqrt{w_y})^2$.
Consequently
\[
 g'\ge cM^{-2}\operatorname{Var}_\pi f-CM^{-2}.
\]

At each $u\in[v/4,v/2]$, the set where $f_x(u)\ge-C_A$ has $\pi$-mass bounded below by a positive constant. Indeed the sites in the half cube with $p_u(x)<\epsilon v^{-d/2}$ carry at most $1/4$ in total for small fixed $\epsilon$, and the upper bound forces at least $c v^{d/2}$ other sites there. Their weights are bounded below. Thus when $g$ is below a fixed negative constant of sufficiently large magnitude,
$g'\ge c_A g^2/v$. Integrating the derivative of $-1/g$ while below this level gives $g(v/2)\ge-C'_A$ regardless of the starting value at $v/4$. Once above the level it cannot cross back down. As $f$ is bounded above, $\sum_x\pi_x(f_x)_-$ is bounded at the midpoint. For each of the two distributions, $f_x\ge-C''_A$ therefore holds on a set of $\pi$-mass at least $3/4$. The intersection has mass at least $1/2$ and $\max_x\pi_x\le C M^{-d}$. This proves the asserted common-set bound. The argument uses conservation in full space and supplies no such lower estimate at a clamp.

\pdfbookmark[1]{AI disclosure}{disclosure}
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\clearpage
\pdfbookmark[1]{References}{references}

\end{document}